\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Cohen's torsion questions and short relative presentations},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Wh}{\operatorname{Wh}}
\newcommand{\SK}{\operatorname{SK}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Dih}{\operatorname{Dih}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\eps}{\varepsilon}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}

\title[Cohen's torsion questions and short relative presentations]{Cohen's torsion questions and short relative presentations}
\author{Fereydoun Memarzanjany}

\date{January 2, 2027}

\begin{abstract}
A cyclic presentation of the trivial group due to Edjvet, Hammond, and Thomas gives counterexamples to Marshall Cohen's 1977 Conjectures A and A$'$. Over $C_5$ we prove that the prescribed retraction is an isomorphism and, separately, that the projected Fox derivative represents nonzero Whitehead torsion. One relative $1$-cell and one $2$-cell realize every class in $\operatorname{Wh}(C_5)$. The shortest one-pair realization of a nonzero class uses five occurrences of the new generator or its inverse. For $E=(C_5)^r$, $r\ge1$, one pair realizes the unit summand of $\operatorname{Wh}(E)$. For $G=\operatorname{Dih}(E)$ or $A_5$, the classes realizable in relative dimension at most two are exactly $2\operatorname{Wh}(G)$. On compact connected orientable smooth $d$-manifolds $M$, $d\ge4$, sums of torsion classes induced by maps $C_5\to\pi_1(M)$ admit $h$-cobordisms with at most one handle of each index one and two and no others. Relative diffeomorphism classification applies for $d\ge5$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Can a single loop and a single disc change the simple homotopy type of a complex relative to a subcomplex, even when the larger space deformation retracts onto the smaller one? Cohen's questions~\cite[pp.~79--80]{Coh1977} connect this problem with group extensions and higher-dimensional variants of Zeeman's collapsibility conjecture. An example from the theory of cyclic presentations gives an affirmative answer to the loop-and-disc question. The key distinction is between killing the new loop in the fundamental group and detecting the change of basis in the cellular chains.

Given a finite connected CW complex $L$ with basepoint $*\in L^{(0)}$ and fundamental group $G=\pi_1(L,*)$, write
\[
\Wh(G) := K_1(\Z G)\big/\langle[\pm g] : g\in G\rangle
\]
as an additive abelian group~\cite[\S6]{Mil1966}. Every class $t\in\Wh(G)$ can be realized as the Whitehead torsion $\tau(K,L)\in\Wh(G)$ of some finite CW pair $(K,L)$ in which $K$ deformation retracts onto $L$ and $K\setminus L$ contains only cells of dimension two and three~\cite[pp.~79--80]{Coh1977}. In relative dimension at most one, connectedness lets us choose a forest of relative edges joining all new vertices to $L$. Every additional edge would add a free generator to $\pi_1$, so there are none. Removing leaves collapses the forest onto $L$ and the torsion vanishes~\cite[Lemma~2.1]{Coh1977}.

\begin{definition}[Cohen's relative cellular dimension]\label{def:cohen-dim}
Let $G$ be a finitely presentable group and let $t\in\Wh(G)$. Following~\cite[pp.~79--80 and~(2.6)]{Coh1977} (compare~\cite[\S3.1, Definition~3.3]{KP2026}), define the \emph{relative cellular dimension} $d_G(t)\in\{0,2,3\}$ to be the minimum of $\dim(K\setminus L)$ over all finite connected CW complexes $L$ equipped with a fixed identification $\pi_1(L,*)\cong G$ and all finite CW pairs $(K,L)$ such that $K$ deformation retracts onto $L$ and $\tau(K,L)=t$, with $d_G(0)=0$. As shown in~\cite[(2.6)]{Coh1977}, $d_G(t)$ depends only on $G$ and $t$, not on the chosen finite model $L$. Define the \emph{relative two-dimensional subset}
\begin{equation}\label{eq:T2-def}
T_2(G) := \{t\in\Wh(G) : d_G(t)\le 2\}.
\end{equation}
Taking the union of two relative $2$-dimensional pairs along $L$ adds their torsions, so $T_2(G)$ is a submonoid of $\Wh(G)$ containing $0$. Whether $T_2(G)$ is closed under negation for arbitrary $G$ was raised separately by Cohen~\cite[p.~88]{Coh1977}.
\end{definition}

Cohen translated the condition $d_G(t)\le 2$ into a purely group-theoretic question on split relative presentations~\cite[Theorem~1 and~\S4]{Coh1977}; see also Metzler~\cite[Part~III]{Met1976}.

\begin{definition}[Admissible relative presentations and the prescribed splitting]\label{def:rel-pres}
Let $G$ be a finitely presentable group, let $m\ge 1$ be an integer, and let $F_m=F(x_1,\ldots,x_m)$ be the free group on $x_1,\ldots,x_m$. Let $\pi:G*F_m\to G$ be the canonical retraction sending $x_j\mapsto 1$ for $1\le j\le m$, split by the canonical inclusion $\iota:G\hookrightarrow G*F_m$, and let $N:=\ker(\pi)=\ncl{x_1,\ldots,x_m}_{G*F_m}$. Note that $N$ is freely generated as a group by the conjugates $\{g x_j g^{-1} : g\in G,\ 1\le j\le m\}$.
\begin{enumerate}
\item\label{itm:rel-pres-ext} A \emph{square relative presentation} $\mathcal{P}=(G;x_1,\ldots,x_m\mid r_1,\ldots,r_m)$ with $r_1,\ldots,r_m\in N$ defines the presented group
\[
G(\mathcal{P}) := (G*F_m)\big/\ncl{r_1,\ldots,r_m}_{G*F_m},
\]
together with the induced retraction $\bar{\pi}:G(\mathcal{P})\to G$ and section $\bar{\iota}:G\hookrightarrow G(\mathcal{P})$ satisfying $\bar{\pi}\circ\bar{\iota}=\id_G$. We call $\mathcal{P}$ a \emph{trivial} extension of $G$ (with respect to this \emph{prescribed splitting}) if $\bar{\pi}:G(\mathcal{P})\to G$ is an isomorphism---equivalently, if $\bar{\iota}:G\to G(\mathcal{P})$ is an isomorphism, or if $\ncl{r_1,\ldots,r_m}_{G*F_m}=N$, or if $x_1,\ldots,x_m\in\ncl{r_1,\ldots,r_m}_{G*F_m}$---and a \emph{proper} extension otherwise.
\item\label{itm:rel-pres-fox} Write each $r_i\in N$ in the free basis of $G$-conjugates as
\[
r_i = \prod_{s=1}^{n_i} g_{i,s} x_{j(i,s)}^{\eps_{i,s}} g_{i,s}^{-1}, \qquad g_{i,s}\in G,\quad \eps_{i,s}\in\{\pm 1\},
\]
and define the \emph{projected Fox matrix} $A(\mathcal{P})=(A_{ij})_{1\le i,j\le m}\in M_m(\Z G)$ by
\begin{equation}\label{eq:fox-matrix}
A_{ij} := \pi\!\left(\frac{\partial r_i}{\partial x_j}\right) = \sum_{\substack{1\le s\le n_i \\ j(i,s)=j}} \eps_{i,s}\, g_{i,s} \in \Z G,
\end{equation}
where $\partial/\partial x_j:G*F_m\to\Z[G*F_m]$ is the left Fox derivation, characterized by $\partial(uv)/\partial x_j=\partial u/\partial x_j + u\,\partial v/\partial x_j$, $\partial g/\partial x_j=0$ for $g\in G$, and $\partial x_k/\partial x_j=\delta_{jk}$. The presentation $\mathcal{P}$ is \emph{admissible} if $A(\mathcal{P})\in\GL_m(\Z G)$, in which case it determines a matrix class $[A(\mathcal{P})]\in\Wh(G)$. A \emph{one-pair} presentation is one with $m=1$.
\end{enumerate}
\end{definition}

By~\cite[Theorem~1 and~(2.4)]{Coh1977}, attaching $1$-cells $e^1_1,\ldots,e^1_m$ at $*$ and $2$-cells $e^2_1,\ldots,e^2_m$ along based loops representing $r_1,\ldots,r_m$ to a marked finite connected CW complex $L$ ($\pi_1(L,*)\cong G$) produces a finite CW pair $(K,L)$ of relative dimension two for which $L\hookrightarrow K$ induces $\bar{\iota}:G\to G(\mathcal{P})$ on $\pi_1$. When $\mathcal{P}$ is trivial and admissible, $\bar{\iota}$ is an isomorphism and the relative cellular chain complex of universal covers
\begin{equation}\label{eq:rel-chains}
0 \longrightarrow C_2(\widetilde{K},\widetilde{L}) \xrightarrow{\;\partial_2\;} C_1(\widetilde{K},\widetilde{L}) \longrightarrow 0
\end{equation}
is a complex of finitely based left $\Z G$-modules concentrated in degrees $2$ and $1$ whose boundary map in the lifted cell bases acts on rows by right multiplication by $A(\mathcal{P})\in\GL_m(\Z G)$. Acyclicity of~\eqref{eq:rel-chains} makes $L\hookrightarrow K$ a homotopy equivalence by Whitehead's theorem, hence a deformation retraction by the CW cofibration property, with torsion
\begin{equation}\label{eq:cohen-sign}
\tau(K,L) = -[A(\mathcal{P})] \in \Wh(G)
\end{equation}
using the convention $(-1)^{n-1}[d_n]$ for the boundary isomorphism in degrees $n,n-1$~\cite[(2.4)]{Coh1977}. Conversely, one can contract a relative forest, base the remaining edges by paths in $L$, then adjust each new loop by a loop of $L$ representing the inverse of its image under the retraction. These basis changes make the new generators project to $1$ and change the lifted bases only by trivial units. The relative Euler characteristic is zero, so as many discs as loops remain. The attaching words now give a trivial admissible square presentation with the same torsion~\cite[Theorem~1]{Coh1977}. For the empty presentation one may add a cancelling pair. Thus $T_2(G)=\{-[A(\mathcal P)]:\mathcal P\text{ trivial admissible}\}$. Kupers and Powell~\cite[\S3.1]{KP2026} use $+[A]$ for the presentation. Our classifications below are invariant under sign. We do not assume this for arbitrary groups.

Motivated by Rothaus's obstruction on dihedral groups~\cite{Rot1976,Rot1977} and the absence of known relative two-dimensional examples, Cohen formulated two equivalent conjectures~\cite[p.~80]{Coh1977}:

\begin{conjecture}[Cohen, 1977]\label{conj:cohen}
\leavevmode
\begin{enumerate}
\item\label{itm:conj-A} \emph{(Conjecture~A, algebraic form.)} Let $G$ be a finitely presentable group and let $\mathcal{P}=(G;x_1,\ldots,x_m\mid r_1,\ldots,r_m)$ be an admissible square relative presentation ($r_i\in\ker(G*F_m\to G)$ and $A(\mathcal{P})\in\GL_m(\Z G)$). If $[A(\mathcal{P})]\ne 0$ in $\Wh(G)$, then $\mathcal{P}$ is a proper extension; that is, $\bar{\pi}:G(\mathcal{P})\to G$ is not an isomorphism.
\item\label{itm:conj-Aprime} \emph{(Conjecture~A$'$, geometric form.)} For every finitely presentable group $G$ and every nonzero class $t\in\Wh(G)$, one has $d_G(t)=3$; equivalently, $T_2(G)=\{0\}$.
\end{enumerate}
\end{conjecture}

For torsion-free $G$ the main theorem of Cohen and Rourke~\cite[pp.~127--128 and \S5]{CR2001} implies that a trivial one-pair extension in Definition~\ref{def:rel-pres} must have relator conjugate to $x^{\pm1}$. Indeed, the coefficient in their conclusion $g x^{\pm1}$ must be trivial on projecting to $G$. For groups with torsion, Kupers and Powell~\cite[\S3.1, Conjecture~1 and Example~3.6]{KP2026} report no known dimension-two example and describe a GAP search over $C_5$. A restriction due to Rothaus and Magurn~\cite{Rot1976,Rot1977,Mag1981}, summarized in~\cite[Example~3.4 and Remark~3.5]{KP2026}, factors through the torsion-free quotient of $\Wh(G)$ modulo doubles. Thus it cannot exclude even classes. Section~\ref{sec:dihedral} proves the particular sign obstruction we need.

Our first main theorem disproves both Conjectures~A and~A$'$, establishes the sharp occurrence threshold over $C_5$, and determines $T_2(G)$ completely for $C_5$, $(C_5)^2$, the generalized dihedral groups $\Dih((C_5)^r)$ for all $r\ge 1$, and the alternating group $A_5$. In these classifications every class of relative dimension at most two has a one-pair realization.

\begin{theorem}[Counterexamples to Conjectures~A and~A$'$, sharp minimum, and finite-group classifications]\label{thm:main}
Let $C_5=\langle c\mid c^5=1\rangle$ and put $u(c):=c+c^{-1}-1=-1+c+c^4\in\Z C_5$ and $\varphi:=(1+\sqrt{5})/2$.
\begin{enumerate}
\item\label{itm:main-c5} \emph{(Cyclic group of order five and sharp minimum.)} Both Conjecture~\ref{conj:cohen}\eqref{itm:conj-A} and Conjecture~\ref{conj:cohen}\eqref{itm:conj-Aprime} are false for $G=C_5$. Specifically, $\Wh(C_5)=\Z[u(c)]$ is infinite cyclic and
\[
T_2(C_5) = \Wh(C_5),
\]
so $d_{C_5}(t)=2$ for every nonzero $t\in\Wh(C_5)$. Every class in $\Wh(C_5)$ admits a one-pair trivial admissible realization over every finite connected CW complex $L$ marked by $\pi_1(L,*)\cong C_5$. Among one-generator, one-relator trivial admissible extensions of $C_5$, the minimum number of occurrences of the new generator and its inverse needed to obtain a nonzero matrix class is five; more generally, any one-pair admissible presentation over $C_5$ with matrix class $k[u(c)]$ ($k\in\Z$) has odd occurrence count $\ell\ge\varphi^{2|k|}$.
\item\label{itm:main-elem} \emph{(Elementary abelian $5$-groups.)} For $E=(C_5)^r$ ($r\ge 1$), the unit summand $(\Z E)^\times/\{\pm e:e\in E\}\subseteq\Wh(E)$ is free abelian of rank $N_r:=(5^r-1)/4$, freely generated by $\{[u(c_L)]\}_{L}$, where $L$ ranges over the $N_r$ cyclic subgroups of order five in $E$ and $c_L$ is a chosen generator of $L$. Every class in this unit summand admits a one-pair realization, so $T_2(E)$ is a subgroup of $\Wh(E)$ containing $5\Wh(E)$. When $r\in\{1,2\}$, $\SK_1(\Z E)=0$ and $T_2(E)=\Wh(E)$.
\item\label{itm:main-dih-a5} \emph{(Generalized dihedral groups and $A_5$.)} Let $\Dih(E)=E\rtimes\langle h\rangle$ for $E=(C_5)^r$ ($r\ge 1$), where $h^2=1$ and $h a h^{-1}=a^{-1}$ for all $a\in E$. Then $\Wh(\Dih(E))$ is free abelian of rank $N_r=(5^r-1)/4$ with explicit basis $\{b_L\}_{L}$ satisfying $2b_L=[u(c_L)]$, while $\Wh(A_5)$ is infinite cyclic of rank~$1$. For both $G=\Dih(E)$ ($r\ge 1$) and $G=A_5$,
\begin{equation}\label{eq:even-subgroup}
T_2(G) = 2\Wh(G).
\end{equation}
Every class in $2\Wh(G)$ admits a one-pair realization (hence has $d_G(t)=2$ when $t\ne 0$), and every class in $\Wh(G)\setminus 2\Wh(G)$ is detected by Rothaus's $\SO(3)$ sign invariant and satisfies $d_G(t)=3$.
\end{enumerate}
\end{theorem}

The algebraic one-pair realizations of Theorem~\ref{thm:main} translate directly into smooth handle decompositions of $h$-cobordisms on compact orientable manifolds in dimensions $d\ge 4$, with smooth diffeomorphism classification beginning at the Barden--Mazur--Stallings threshold $d\ge 5$ (cobordism dimension $d+1\ge 6$).

\begin{theorem}[Smooth $h$-cobordisms with one $1$-handle and one $2$-handle]\label{thm:handles}
Let $M$ be a compact, connected, orientable smooth $d$-manifold (possibly with nonempty boundary $\partial M$), where $d\ge 4$, and let $G=\pi_1(M,*)$. Denote by $U_5(G)\le\Wh(G)$ the subgroup generated by the images $\psi_*(\Wh(C_5))$ over all group homomorphisms $\psi:C_5\to G$.
\begin{enumerate}
\item\label{itm:handles-real} \emph{(Realization for all $d\ge 4$.)} For every $t\in U_5(G)$, there exists a smooth $h$-cobordism $(W;M,\partial_+ W)$ relative to $\partial M$ (so $\partial W = M \cup (\partial M\times[0,1]) \cup \partial_+ W$ and both inclusions $M\hookrightarrow W$ and $\partial_+ W\hookrightarrow W$ are homotopy equivalences) built from $M\times[0,1]$ by attaching at most one $1$-handle and one $2$-handle such that $\tau(W,M)=t$. When $G$ is $C_5$, $(C_5)^2$, $\Dih((C_5)^r)$ ($r\ge 1$), or $A_5$, one has $U_5(G)=T_2(G)$.
\item\label{itm:handles-class} \emph{(Classification for $d\ge 5$.)} Assume $d\ge 5$. Every smooth $h$-cobordism $(W';M,N')$ relative to $\partial M$ satisfying $\tau(W',M)\in U_5(G)$ is diffeomorphic, relative to $M\cup(\partial M\times[0,1])$, to a smooth $h$-cobordism built from $M\times[0,1]$ using at most one $1$-handle and one $2$-handle. In particular, when $G\in\{C_5,(C_5)^2,\Dih((C_5)^r),A_5\}$ and $d\ge 5$, a smooth $h$-cobordism on $M$ relative to $\partial M$ admits a relative handle decomposition with handles of index at most two if and only if its torsion lies in $T_2(G)$, and in that case a single $1$-handle and $2$-handle (or none when the torsion vanishes) suffice.
\end{enumerate}
\end{theorem}

\begin{remark}[Attribution, antecedent ingredients, and exact mathematical boundaries]\label{rem:attribution-scope}
The construction uses the following earlier results and conventions.
\begin{enumerate}
\item \emph{Cyclic presentations.} Edjvet, Hammond, and Thomas~\cite{EHT2001} found the trivial cyclic presentation used here. It refutes Dunwoody's prediction~\cite[p.~191]{Joh1976}, \cite{Dun1995} that the exponent polynomial of a trivial cyclic presentation must be $\pm t^j$. We use the first five-generator row attributed to them in Havas and Robertson~\cite[pp.~487--489]{HR2003}. These authors give both the polynomial and the composition rule, tracing composition to B.~H.~Neumann~\cite{Neu1979} (see also~\cite{HR2000}). Their discussion of composition for Andrews--Curtis moves refers to Miasnikov~\cite[\S6]{Mia1999}. The split extension is also classical~\cite[\S3]{HR2003}. For example, Cremona and Edjvet~\cite[\S1, Problems~1 and~2]{CE2010} count length in both generators of a split presentation, whereas our minimum counts only occurrences of the new letter. After reindexing modulo five the exponent polynomial is Cohen's projected derivative, the classical unit $c+c^{-1}-1$~\cite[p.~88]{Coh1977}, \cite[Example~1.1.6(3)]{DGM2013}. The obstruction to odd multiples in the order-ten group goes back to Rothaus~\cite[p.~285]{Rot1976}, \cite[Theorem~11]{Rot1977}, as noted in~\cite[p.~83, before~(2.7)]{Coh1977}. See also~\cite{Mag1981}.
\item \emph{Separation of normal closure from the Whitehead class.} In Section~\ref{sec:cyclic} we separate the two requirements of Conjecture~\ref{conj:cohen} completely: Lemma~\ref{lem:splitting} establishes normal closure $x\in\ncl{W_c}_{C_5*\langle x\rangle}$ in the non-abelian free kernel $N\cong F_5$ and hence the prescribed splitting $(C_5*\langle x\rangle)/\ncl{W_c}\xrightarrow{\sim} C_5$, whereas Lemma~\ref{lem:nonzero-wh} independently proves invertibility and nonvanishing of $[u(c)]\in\Wh(C_5)$ by an ordinary-determinant argument requiring no structure theorem for $\Wh(C_5)$. Appendix~\ref{app:cert} gives a 59-product free-group derivation proving normal closure only; all $K$-theoretic, sign, and manifold steps rest on the proofs in Sections~\ref{sec:cyclic}--\ref{sec:geometry}. Notice that in the free kernel $N$, the projected Fox row alone cannot certify normal generation: Connelly's three-letter word $X_0 X_1^{-1} X_2$~\cite[Example~(4.5)]{Coh1977} shares the exact Fox row $1-c+c^2$ of $c W_c c^{-1}$ yet defines a proper extension mapping onto $A_5$ (Proposition~\ref{prop:min-five} and Remark~\ref{rem:connelly-kp}). By contrast, passing to the abelianized-kernel semidirect product $\Z C_5\rtimes C_5=(C_5*\langle x\rangle)/[N,N]$ makes the two $X_2^{\pm 1}$ factors commute and cancel to a three-factor word whose normal generation of $\Z C_5$ reduces immediately to invertibility of $u(c)$.
\item \emph{Comparison with simple-equivalence degree tests and absolute conjectures.} In Proposition~\ref{prop:fixed-base}, fixing the base relator $c^5$ separates $(c^5,W_c)$ from $(c^5,x)$ under relative moves and stabilizations because their relative Whitehead torsions over $\langle c\mid c^5\rangle$ differ ($-[u(c)]\ne 0$). Consequently, the pair does not satisfy the simple-homotopy-equivalence premise of the relative generalized Andrews--Curtis conjecture (for which counterexamples with vanishing torsion were recently constructed by Sadofschi Costa~\cite[Theorem~A]{SC2026}), nor does it fall under continuous Lie-group orientation-degree comparisons that assume a simple equivalence fixing the base. Conversely, Lemma~\ref{lem:rothaus-sign} uses a trivial extension (unique identity preimage on $\SO(3)^m$) to constrain which torsions can occur in relative dimension two. If the base relator is allowed to move, the argument no longer supplies a fixed relative pair. This change alone does not kill $\Wh(C_5)$. Passing to the trivial group does kill the class. No assertion about ordinary or stable Andrews--Curtis moves on presentations of the trivial group or about Zeeman's two-dimensional conjecture follows.
\end{enumerate}
\end{remark}

Sections~\ref{sec:cyclic}--\ref{sec:geometry} give the proofs. Section~\ref{sec:checks} describes finite checks and Appendix~\ref{app:cert} supplies the complete certificate.

\section{Methodology}\label{sec:methodology}

We describe the provenance of the proofs and the scope of the computations.

\subsection*{Human direction and AI contributions}
Fereydoun Memarzanjany directed the research project and set its scope and standards for verification and presentation. The mathematical investigation, computations, literature searches, writing and internal reviews used the following AI tools.

AI research sessions using Anthropic Claude Opus~5.6 recorded the cyclic word, connected it to Cohen's conjectures, traced it to Edjvet, Hammond, and Thomas, and obtained the first project arguments for $C_5$ and $D_{10}$. Separate work with that model concerned signs for simple relative equivalences. The unique-solution argument here follows Rothaus.

OpenAI GPT-6.3 Astra research and review sessions developed the 59-product certificate, the length argument, the group classifications and the handle applications. Earlier reviews contributed the ordinary-determinant proof, the quantitative occurrence bound, the conductor equivariance argument and the signed Gram identity.

Google Gemini~4 Carbon drafted the manuscript, developed details of the splitting, integral induction, subgroup and handle proofs, and wrote Python checks. OpenAI GPT-6.3 Astra (Codex, maximum reasoning effort) reviewed that draft, independently replayed the certificate and finite tests, checked references, and prepared this revision. Its changes include corrections to the permutation and transfer calculations, an explicit comparison of relative elementary groups, the handle-to-cell argument, the computational account and bibliography.

\subsection*{Literature and attribution}
The cyclic word and its attribution are taken from Havas and Robertson~\cite[p.~488]{HR2003}. Our account of Cohen's original formulations draws on earlier readings of~\cite{Coh1977} and the modern exposition in~\cite[\S3.1]{KP2026}. For the historical obstruction and the dihedral Whitehead group we also use~\cite[Example~3.4 and Remark~3.5]{KP2026} and~\cite[\S5.2]{LO2009}. Direct copies of some original articles, including those of Edjvet--Hammond--Thomas, Rothaus and Magurn, were unavailable during revision. We claim no priority for these ingredients.

\subsection*{Data availability, computational verification, and formalization status}
The certificate is printed in full in Appendix~\ref{app:cert}. Section~\ref{sec:checks} gives the verification rules. Python~3.12.3 was used for finite consistency checks. The certificate establishes free-group normal closure only. The geometric and algebraic conclusions depend on the written proofs. We claim no Lean verification of this paper.

\section{The cyclic witness: prescribed splitting, Whitehead class, and sharp minimum}\label{sec:cyclic}

Throughout this section let $C_5=\langle c\mid c^5=1\rangle$. For any group $G$, any element $a\in G$ satisfying $a^5=1$, and a new generator $x$ of infinite order in $G*\langle x\rangle$, write $X_i := a^i x a^{-i}$ with indices read modulo~$5$, and define the five-occurrence word
\begin{equation}\label{eq:Wc-def}
W_a(x) := X_0^{-1} X_2^{-1} X_1 X_4 X_2
= x^{-1} a^2 x^{-1} a^{-1} x a^3 x a^3 x a^{-2} \in \ker(G*\langle x\rangle\to G).
\end{equation}
To address Conjecture~\ref{conj:cohen} cleanly, we establish the prescribed splitting of $(C_5;\allowbreak x\mid W_c)$ and the nonvanishing of its projected Fox matrix class in two separate lemmas.

\subsection{Normal closure and the prescribed splitting over \texorpdfstring{$C_5$}{C5}}\label{subsec:splitting}

\begin{lemma}[Free-kernel normal closure and prescribed splitting]\label{lem:splitting}
In $C_5*\langle x\rangle$, let $\pi:C_5*\langle x\rangle\to C_5$ be the canonical projection sending $x\mapsto 1$ and $N:=\ker(\pi)=\ncl{x}_{C_5*\langle x\rangle}$. Then:
\begin{enumerate}
\item\label{itm:split-free} The subgroup $N$ is freely generated by $X_0,X_1,X_2,X_3,X_4$, where $X_i=c^i x c^{-i}$, and $\ncl{W_c}_{C_5*\langle x\rangle}=\ncl{c^k W_c c^{-k} : 0\le k\le 4}_N$.
\item\label{itm:split-ncl} One has $x=X_0\in\ncl{W_c}_{C_5*\langle x\rangle}$, and hence $\ncl{W_c}_{C_5*\langle x\rangle}=N$.
\item\label{itm:split-iso} In the presented group $G(C_5;x\mid W_c)=(C_5*\langle x\rangle)/\ncl{W_c}_{C_5*\langle x\rangle}$, the induced canonical projection $\bar{\pi}:G(C_5;x\mid W_c)\to C_5$ and canonical inclusion $\bar{\iota}:C_5\hookrightarrow G(C_5;x\mid W_c)$ are mutually inverse group isomorphisms.
\end{enumerate}
\end{lemma}

\begin{proof}
Every element of $C_5*\langle x\rangle$ reduces uniquely to an alternating product $c^{i_0} x^{e_1} c^{i_1}\cdots x^{e_k} c^{i_k}$ with $i_0,i_k\in\{0,1,2,3,4\}$, $i_1,\ldots,i_{k-1}\in\{1,2,3,4\}$, and $e_1,\ldots,e_k\in\Z\setminus\{0\}$. Writing $s_r\equiv i_0+\cdots+i_{r-1}\pmod 5$, this element lies in $N=\ker(\pi)$ if and only if $s_{k+1}\equiv 0\pmod 5$, in which case it rewrites uniquely as $X_{s_1}^{e_1} X_{s_2}^{e_2}\cdots X_{s_k}^{e_k}$ in the free group on $\{X_0,\ldots,X_4\}$. Conjugation by $c$ permutes this free basis cyclically via $c X_i c^{-1}=X_{i+1}$. Since $N\trianglelefteq C_5*\langle x\rangle$ and every element of $C_5*\langle x\rangle$ has the form $n c^k$ with $n\in N$ and $0\le k\le 4$, conjugating $W_c$ by $n c^k$ equals $n (c^k W_c c^{-k}) n^{-1}$, proving~\eqref{itm:split-free}.

For~\eqref{itm:split-ncl}, the first five-generator irreducible cyclic presentation of the trivial group discovered by Edjvet, Hammond, and Thomas~\cite{EHT2001}, as recorded by Havas and Robertson~\cite[p.~488]{HR2003}, is defined by $W_{\mathrm{EHT}}:=X_0^{-1} X_1^{-1} X_3 X_2 X_1$. Because $2$ is invertible modulo~$5$, the free-group automorphism of $N$ given by $X_i\mapsto X_{2i}$ sends $W_{\mathrm{EHT}}$ to $X_0^{-1} X_2^{-1} X_1 X_4 X_2 = W_c$ and permutes the five cyclic shifts $\{c^k W_{\mathrm{EHT}} c^{-k}\}_{k=0}^4$ onto $\{c^k W_c c^{-k}\}_{k=0}^4$. Independently of any external coset enumeration, Appendix~\ref{app:cert} exhibits an explicit 59-step derivation in $N$ starting from row~$0$ equal to $W_c$ in which each subsequent row is obtained from two earlier rows by cyclic rotation, word inversion, uniform index translation $X_i\mapsto X_{i+k}$ modulo~$5$, multiplication, and free and cyclic reduction, terminating at row~$59$ equal to $X_0=x$. Inversion, rotation and translation preserve membership in the normal closure of the five shifts. Products of two members stay in that subgroup, free reduction preserves the represented element and cyclic reduction conjugates it. Induction therefore puts $X_0$ in $\ncl{W_c}_{C_5*\langle x\rangle}$. Conjugating by $c^i$ supplies every $X_i$, and the reverse inclusion follows from $\pi(W_c)=1$.

Finally, since $\pi(W_c)=1$, $\pi$ descends to $\bar{\pi}:(C_5*\langle x\rangle)/\ncl{W_c}\to C_5$ with $\bar{\pi}\circ\bar{\iota}=\id_{C_5}$. Conversely, $\ker(\bar{\pi})=N/\ncl{W_c}=1$ by~\eqref{itm:split-ncl}, so $\bar{\pi}$ is injective and $\bar{\iota}=\bar{\pi}^{-1}$, proving~\eqref{itm:split-iso}.
\end{proof}

\subsection{Projected Fox unit and nonzero Whitehead class}\label{subsec:nonzero-class}

\begin{lemma}[Admissibility and direct nonvanishing in $\Wh(C_5)$]\label{lem:nonzero-wh}
Let $\mathcal{P}_c=(C_5;x\mid W_c)$. Then:
\begin{enumerate}
\item\label{itm:wh-unit} The projected Fox matrix of $\mathcal{P}_c$ is the $1\times 1$ matrix $(u(c))$ over $\Z C_5$, where
\begin{equation}\label{eq:uc-unit}
u(c) = -1 - c^2 + c + c^4 + c^2 = c + c^{-1} - 1 \in (\Z C_5)^\times,
\end{equation}
equal to $-1+c+c^4$, with two-sided inverse $u(c^2) = -1 + c^2 + c^3 = c^2 + c^{-2} - 1$. In particular, $\mathcal{P}_c$ is admissible.
\item\label{itm:wh-det} Without assuming the structure of $\Wh(C_5)$, the ordinary determinant over the commutative ring $\Z C_5$ induces a group homomorphism
\begin{equation}\label{eq:det-wh}
\overline{\det} : \Wh(C_5) \longrightarrow (\Z C_5)^\times \big/ \{\pm c^j : 0\le j\le 4\},
\end{equation}
under which $\overline{\det}([u(c)])\ne 1$. Consequently $[u(c)]\ne 0$ and $-[u(c)]\ne 0$ in $\Wh(C_5)$.
\item\label{itm:wh-inf} Evaluating at $\zeta=e^{2\pi i/5}$ gives $u(\zeta)=-\varphi^{-2}$ and $u(\zeta^2)=-\varphi^2$, where $\varphi=(1+\sqrt{5})/2$, so $[u(c)]$ has infinite order in $\Wh(C_5)$ and generates $\Wh(C_5)\cong\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Applying~\eqref{eq:fox-matrix} to $W_c = X_0^{-1} X_2^{-1} X_1 X_4 X_2$ sums the signed conjugating powers of $c$ to $-1-c^2+c+c^4+c^2=-1+c+c^4=u(c)$ (the two $X_2^{\pm 1}$ occurrences cancel upon projection to $\Z C_5$, although they are separated in the free group $N$). Direct multiplication in $\Z C_5$ yields
\begin{align*}
u(c)\,u(c^2) &= (-1+c+c^4)(-1+c^2+c^3) \\
             &= 1 + (c+c^2+c^3+c^4) - (c+c^2+c^3+c^4) = 1,
\end{align*}
proving~\eqref{itm:wh-unit}.

For~\eqref{itm:wh-det}, because $\Z C_5$ is commutative, $\det:\GL_n(\Z C_5)\to(\Z C_5)^\times$ is multiplicative, satisfies $\det(M\oplus 1)=\det(M)$, and sends every elementary transvection $I_n + r E_{pq}$ ($p\ne q$) to~$1$. Hence $\det$ descends to $K_1(\Z C_5)\to(\Z C_5)^\times$, and quotienting by the image $\{\pm c^j : 0\le j\le 4\}$ of the trivial units $\langle[\pm c^j]\rangle\le K_1(\Z C_5)$ yields~\eqref{eq:det-wh}. On the $1\times 1$ matrix $(u(c))$, $\det(u(c))=-1+c+c^4$ has three nonzero coefficients in the $\Z$-basis $\{1,c,c^2,c^3,c^4\}$ of $\Z C_5$, whereas every signed group element $\pm c^j$ has exactly one nonzero coefficient. Therefore $u(c)\notin\{\pm c^j\}$, so $\overline{\det}([u(c)])\ne 1$ and $\pm[u(c)]\ne 0$ in $\Wh(C_5)$.

For~\eqref{itm:wh-inf}, $2\cos(2\pi/5)=\varphi-1$ and $2\cos(4\pi/5)=-\varphi$, whence
\begin{align*}
u(\zeta) &= 2\cos(2\pi/5)-1 = \varphi-2 = -\varphi^{-2}, \\
u(\zeta^2) &= 2\cos(4\pi/5)-1 = -\varphi-1 = -\varphi^2.
\end{align*}
The ring homomorphism $\chi_1:\Z C_5\to\CC$ sending $c\mapsto\zeta$ induces $[M]\mapsto|\det\chi_1(M)|\in\R_{>0}$ on $\Wh(C_5)$ because $|\chi_1(\pm c^j)|=1$. Since $\varphi^{-2}\ne 1$ in the torsion-free group $\R_{>0}$, $[u(c)]$ has infinite order. For generation we use the classical computation recalled in~\cite[p.~88]{Coh1977} and explicitly in~\cite[Example~1.1.6(3)]{DGM2013}. In particular the unit displayed there is $u(c)$ itself, with inverse $u(c^2)$.
\end{proof}

\begin{corollary}[Disproof of Cohen's Conjectures~A and~A$'$]\label{cor:refute-cohen}
Both parts of Conjecture~\ref{conj:cohen} fail for $G=C_5$:
\begin{enumerate}
\item The one-pair presentation $\mathcal{P}_c=(C_5;x\mid W_c)$ is admissible and has $[A(\mathcal{P}_c)]=[u(c)]\ne 0$ in $\Wh(C_5)$ by Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-unit}--\eqref{itm:wh-det}, yet $\bar{\pi}:G(\mathcal{P}_c)\to C_5$ and $\bar{\iota}:C_5\hookrightarrow G(\mathcal{P}_c)$ are inverse isomorphisms by Lemma~\ref{lem:splitting}\eqref{itm:split-iso}, refuting Conjecture~A.
\item Let $L$ be any finite connected CW complex equipped with an identification $\pi_1(L,*)\cong C_5$ (for example, the two-dimensional presentation complex of $\langle c\mid c^5=1\rangle$, without requiring asphericity). Attaching one $1$-cell $x$ and one $2$-cell along $W_c$ yields a finite CW pair $(K,L)$ of relative dimension two such that $K$ deformation retracts onto $L$ with $\tau(K,L)=-[u(c)]\ne 0$. By~\cite[Lemma~2.1]{Coh1977}, $d_{C_5}(-[u(c)])=2<3$, refuting Conjecture~A$'$.
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(1) is immediate from Lemmas~\ref{lem:splitting}\eqref{itm:split-iso} and~\ref{lem:nonzero-wh}\eqref{itm:wh-det}, which requires no calculation of $\Wh(C_5)$ beyond~\eqref{eq:det-wh}. For~(2), Lemma~\ref{lem:splitting}\eqref{itm:split-iso} implies that $L\hookrightarrow K$ induces the prescribed isomorphism on $\pi_1$, so the inverse image $\widetilde{L}$ of $L$ in $\widetilde{K}$ is the universal cover of $L$ and the relative cellular chain complex~\eqref{eq:rel-chains} is $0\to\Z C_5\xrightarrow{\cdot u(c)}\Z C_5\to 0$ in degrees $2,1$. Invertibility of $u(c)$ (Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-unit}) makes $\widetilde{L}\hookrightarrow\widetilde{K}$ a homology equivalence between simply connected CW complexes, hence $L\hookrightarrow K$ is a homotopy equivalence and $(K,L)$ deformation retracts onto $L$ with $\tau(K,L)=-[u(c)]\ne 0$ by~\eqref{eq:cohen-sign} and Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-det}. Since $\tau(K,L)\ne 0$, Lemma~2.1 of~\cite{Coh1977} excludes relative dimension $\le 1$, giving $d_{C_5}(-[u(c)])=2$.
\end{proof}

\subsection{Noncommutative composition and the sharp five-occurrence minimum}\label{subsec:composition-min}

To realize arbitrary multiples and images in nonabelian target groups with a single generator--relator pair, we use the relative form of the composition construction of Havas and Robertson~\cite[p.~489]{HR2003}.

\begin{lemma}[Noncommutative one-pair composition and realization of $U_5(G)$]\label{lem:comp}
Let $G$ be a finitely presentable group and let $N=\ker(\pi:G*\langle x\rangle\to G)$.
\begin{enumerate}
\item\label{itm:comp-prod} Suppose $P(x),Q(x)\in N$ each normally generate $N$ in $G*\langle x\rangle$. Let $(P\circ Q)(x):=P(Q(x))\in N$ be obtained by substituting $Q(x)$ for $x$ in $P(x)$. Then $P\circ Q$ normally generates $N$ in $G*\langle x\rangle$, and its projected Fox derivative in $\Z G$ is
\begin{equation}\label{eq:comp-fox}
A(P\circ Q) = A(P)\,A(Q)
\end{equation}
in that multiplication order, without assuming commutativity of $G$.
\item\label{itm:comp-subgrp} Every class in the subgroup $U_5(G)\le\Wh(G)$ generated by all images $\psi_*(\Wh(C_5))$ under homomorphisms $\psi:C_5\to G$ admits a one-pair trivial admissible realization over every finite connected CW complex $L$ marked by $\pi_1(L,*)\cong G$. In particular, $U_5(G)\subseteq T_2(G)$ and $U_5(G)=-U_5(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{itm:comp-prod}, since $x\in\ncl{P(x)}_{G*\langle x\rangle}$, there is an identity $x=\prod_{t=1}^M w_t(x) P(x)^{\delta_t} w_t(x)^{-1}$ in $G*\langle x\rangle$ with $w_t(x)\in G*\langle x\rangle$ and $\delta_t\in\{\pm 1\}$. Applying the endomorphism of $G*\langle x\rangle$ fixing $G$ pointwise and sending $x\mapsto Q(x)$ gives
\[
Q(x) = \prod_{t=1}^M w_t(Q(x))\, P(Q(x))^{\delta_t}\, w_t(Q(x))^{-1} \in \ncl{P(Q(x))}_{G*\langle x\rangle}.
\]
Because $\ncl{P(Q(x))}_{G*\langle x\rangle}$ is normal in $G*\langle x\rangle$ and contains $Q(x)$, it contains $\ncl{Q(x)}_{G*\langle x\rangle}=N$. Next write $P(x)=\prod_{s=1}^n g_s x^{\eps_s} g_s^{-1}$ with $g_s\in G$ and $\eps_s\in\{\pm 1\}$, so $P(Q(x))=\prod_{s=1}^n g_s Q(x)^{\eps_s} g_s^{-1}$. Since $\pi(Q(x))=1$, the left Fox chain rule gives $\pi(\partial(Q(x)^{-1})/\partial x)=-\pi(Q(x)^{-1})\pi(\partial Q(x)/\partial x)=-A(Q)$ and
\[
\pi\!\left(\frac{\partial(g_s Q(x)^{\eps_s} g_s^{-1})}{\partial x}\right)
= g_s\,\pi\!\left(\frac{\partial(Q(x)^{\eps_s})}{\partial x}\right)
= \eps_s g_s\, A(Q).
\]
Since each prefix $\prod_{r<s} g_r Q(x)^{\eps_r} g_r^{-1}$ projects under $\pi$ to~$1$, summing over $s=1,\ldots,n$ yields $A(P\circ Q)=\bigl(\sum_{s=1}^n \eps_s g_s\bigr)A(Q)=A(P)A(Q)$, proving~\eqref{eq:comp-fox}.

For~\eqref{itm:comp-subgrp}, if $\psi:C_5\to G$ sends $c\mapsto a$, then $a^5=1$ and the induced homomorphism $C_5*\langle x\rangle\to G*\langle x\rangle$ carries the identity $x\in\ncl{W_c}_{C_5*\langle x\rangle}$ of Lemma~\ref{lem:splitting}\eqref{itm:split-ncl} to $x\in\ncl{W_a}_{G*\langle x\rangle}$, with $A(W_a)=u(a)=\psi(u(c))$. Similarly, applying $\psi$ after the automorphism $c\mapsto c^2$ of $C_5$ shows that $W_{a^2}$ normally generates $N$ with $A(W_{a^2})=u(a^2)=u(a)^{-1}$, representing $-\psi_*([u(c)])$ in $\Wh(G)$ (note that inverting the relator $W_a\mapsto W_a^{-1}$ multiplies $A(W_a)$ by $-1\in\pm G$ and does \emph{not} negate its Whitehead class). Any element of $U_5(G)$ has the form $-\sum_{q=1}^K \eta_q \psi_{q*}([u(c)])$ with $\eta_q\in\{\pm 1\}$ and $\psi_q(c)=a_q$ (taking $K=0$ and relator $x$ for the zero class); composing the corresponding words $W_{a_q}$ (for $\eta_q=+1$) and $W_{a_q^2}$ (for $\eta_q=-1$) via~\eqref{itm:comp-prod} produces a single relator $r(x)\in N$ normally generating $N$ with $-[A(r)]=-\sum_{q=1}^K \eta_q[u(a_q)]$, realizing the prescribed torsion over $L$ with one $1$-cell and one $2$-cell.
\end{proof}

Over $G=C_5$, determinant splitting $K_1(\Z C_5)\cong(\Z C_5)^\times\oplus\SK_1(\Z C_5)$ with $\SK_1(\Z C_5)=0$~\cite[Proposition~4.14]{BMS1967} and $\Wh(C_5)=\Z[u(c)]$ expresses every unit of $\Z C_5$ uniquely as $\pm c^j u(c)^k$ ($0\le j\le 4$, $k\in\Z$); conjugating the composite relator of Lemma~\ref{lem:comp} by $c^j$ and inverting when the sign is $-1$ realizes every individual unit of $\Z C_5$ as $A(\mathcal{P})$ for a one-pair trivial extension. We now show that five occurrences of $x^{\pm 1}$ are best possible.

\begin{proposition}[Exponential length bound and sharp five-occurrence minimum]\label{prop:min-five}
Let $\mathcal{P}=(C_5;x\mid r)$ be a one-generator, one-relator admissible relative presentation with $r\in N=\ker(C_5*\langle x\rangle\to C_5)$, written $r=\prod_{s=1}^\ell c^{i_s} x^{\eps_s} c^{-i_s}$ ($\eps_s\in\{\pm 1\}$, $0\le i_s\le 4$) so that $r$ has $\ell$ occurrences of $x^{\pm 1}$ as a word in the free basis $\{X_0,\ldots,X_4\}$ (counting without requiring free reduction).
\begin{enumerate}
\item\label{itm:min-exp} If $[A(\mathcal{P})]=k[u(c)]$ in $\Wh(C_5)$ ($k\in\Z$), then $\ell$ is odd and
\begin{equation}\label{eq:length-bound}
\ell \ge \varphi^{2|k|}, \qquad \varphi=\frac{1+\sqrt{5}}{2}.
\end{equation}
In particular, $\ell\ge 7$ whenever $|k|\ge 2$, and a word with $\ell=5$ occurrences can realize only the two primitive nonzero classes $\pm[u(c)]$ or $0$.
\item\label{itm:min-five} Among one-generator, one-relator trivial admissible extensions of $C_5$, the minimum number of occurrences of $x$ and $x^{-1}$ needed to obtain a nonzero matrix class in $\Wh(C_5)$ is five.
\end{enumerate}
\end{proposition}

\begin{proof}
For~\eqref{itm:min-exp}, the augmentation $\eps:\Z C_5\to\Z$ ($c\mapsto 1$) sends $(\Z C_5)^\times$ to $\{\pm 1\}$, so $\sum_{s=1}^\ell \eps_s = \eps(A(\mathcal{P}))=\pm 1$, forcing $\ell$ to be odd. Since $[A(\mathcal{P})]=k[u(c)]$, we have $A(\mathcal{P})=\pm c^j u(c)^k$ for some $0\le j\le 4$. Evaluating at the two characters $\chi_1(c)=\zeta=e^{2\pi i/5}$ and $\chi_2(c)=\zeta^2$ gives $|\chi_1(A(\mathcal{P}))|=\varphi^{-2k}$ and $|\chi_2(A(\mathcal{P}))|=\varphi^{2k}$ by Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-inf}, so $\max_{m\in\{1,2\}}|\chi_m(A(\mathcal{P}))|=\varphi^{2|k|}$. On the other hand, $\chi_m(A(\mathcal{P}))=\sum_{s=1}^\ell \eps_s \zeta^{m i_s}$ is a sum of $\ell$ complex numbers of modulus~$1$, so the triangle inequality gives $\ell\ge\varphi^{2|k|}$. When $|k|\ge 2$, $\varphi^{2|k|}\ge\varphi^4=(7+3\sqrt{5})/2>6.85$, and oddness of $\ell$ forces $\ell\ge 7$.

For~\eqref{itm:min-five}, Lemma~\ref{lem:splitting} and Lemma~\ref{lem:nonzero-wh} achieve $[u(c)]\ne 0$ at $\ell=5$, and $\ell$ must be odd. At $\ell=1$, $r=X_i^{\pm 1}$ has matrix $\pm c^i$, whose Whitehead class is zero. Suppose $\ell=3$, and consider any word $r$ of length three in $\{X_0^{\pm 1},\ldots,X_4^{\pm 1}\}$. If all three signs $\eps_s$ agreed, $\eps(A(\mathcal{P}))=\pm 3\notin\{\pm 1\}$, contradicting admissibility; hence after possibly replacing $r$ by $r^{-1}$ (which preserves $\ncl{r}$ and multiplies $A(\mathcal{P})$ by $-1$), $r$ has two positive signs and one negative sign. After cyclically rotating $r$ in $N$ and conjugating by a power of $c$ (which preserve $\ncl{r}_{C_5*\langle x\rangle}$ and multiply $A(\mathcal{P})$ by $c^k$), we obtain
\[
r_0 = X_0^{-1} X_i X_j, \qquad i,j\in\{0,1,2,3,4\}, \qquad A(r_0) = -1 + c^i + c^j.
\]
We analyze all $25$ pairs $(i,j)$:
\begin{itemize}
\item If $i=0$ or $j=0$, then $A(r_0)$ is a monomial $c^j$ or $c^i$, giving $[A(r_0)]=0$.
\item If $i=j\ne 0$, consider the ring homomorphism $\Z C_5\to\F_{31}$ sending $c^i\mapsto 16\equiv 2^{-1}\pmod{31}$ (valid since $i\not\equiv 0\pmod 5$ and $2^5=32\equiv 1\pmod{31}$). It sends $-1+2c^i$ to $-1+1=0\in\F_{31}$, so $A(r_0)$ is not a unit in $\Z C_5$.
\item If $j\equiv 2i\pmod 5$ with $i\ne 0$ (or symmetrically $i\equiv 2j\pmod 5$ with $j\ne 0$), interchange $i,j$ if necessary and map $\Z C_5\to\F_{11}$ by sending $c^i\mapsto 3$ (valid since $3^5=243=22\cdot 11+1\equiv 1\pmod{11}$). This sends $-1+c^i+c^{2i}$ to $-1+3+9=11\equiv 0\pmod{11}$, so again $A(r_0)$ is not a unit.
\item In the remaining four pairs, $j\equiv -i\pmod 5$ with $i\in\{1,2,3,4\}$. Applying the automorphism of $C_5$ sending $c^i\mapsto c$, conjugating by $c$, and cyclically rotating $X_1^{-1} X_2 X_0$ to $X_0 X_1^{-1} X_2$ reduces every such word to
\begin{equation}\label{eq:connelly-word}
r_{\mathrm{Con}} := X_0 X_1^{-1} X_2 = x c x^{-1} c x c^{-2}, \qquad A(r_{\mathrm{Con}}) = 1 - c + c^2 = c\,u(c).
\end{equation}
\end{itemize}
Although $1-c+c^2 = c(c^{-1}-1+c) = c\,u(c)$ is a unit of $\Z C_5$ representing the nontrivial class $[u(c)]\in\Wh(C_5)$, Connelly's permutation witness~\cite[Example~(4.5)]{Coh1977} defines a homomorphism $C_5*\langle x\rangle\to S_5$ by
\begin{equation}\label{eq:connelly-perms}
c \longmapsto \sigma = (1\,2\,3\,4\,5), \qquad x \longmapsto \tau = (2\,1\,4\,3\,5),
\end{equation}
where permutations act on $\{1,2,3,4,5\}$ with the rightmost permutation applied first. Computing the images of each point $1,2,3,4,5$ under $\tau\sigma\tau^{-1}\sigma\tau\sigma^{-2}$ gives
\begin{align*}
1 &\mapsto 4 \mapsto 3 \mapsto 4 \mapsto 1 \mapsto 2 \mapsto 1, &
2 &\mapsto 5 \mapsto 2 \mapsto 3 \mapsto 4 \mapsto 5 \mapsto 2, \\
3 &\mapsto 1 \mapsto 4 \mapsto 5 \mapsto 3 \mapsto 4 \mapsto 3, &
4 &\mapsto 2 \mapsto 1 \mapsto 2 \mapsto 5 \mapsto 1 \mapsto 4, \\
5 &\mapsto 3 \mapsto 5 \mapsto 1 \mapsto 2 \mapsto 3 \mapsto 5, & &
\end{align*}
so $\tau\sigma\tau^{-1}\sigma\tau\sigma^{-2}=\id$ while $\sigma^5=\id$ and $\tau\ne\id$. Thus $x\notin\ncl{r_{\mathrm{Con}}}_{C_5*\langle x\rangle}$ and $(C_5;x\mid r_{\mathrm{Con}})$ is a proper extension, completing~\eqref{itm:min-five}.
\end{proof}

\begin{remark}[Equal Fox matrices and the permutation image of Connelly's extension]\label{rem:connelly-kp}
Comparing~\eqref{eq:connelly-word} with Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-unit} shows that the proper extension $(C_5;x\mid X_0 X_1^{-1} X_2)$ and the trivial extension $(C_5;x\mid c W_c c^{-1})$ have the \emph{exact same} projected Fox matrix $1-c+c^2=c\,u(c)$. Furthermore, both $5$-cycles $\sigma=(1\,2\,3\,4\,5)$ and $\tau=(2\,1\,4\,3\,5)$ in~\eqref{eq:connelly-perms} are even permutations and generate $A_5$. Indeed the subgroup contains two distinct order-five subgroups, as they are not powers of one another. Thus it has at least six Sylow $5$-subgroups by Sylow's theorem. Its order is divisible by $5$ and at least $25$, and divides $60$. An index-two subgroup is impossible since $A_5$ is generated by $3$-cycles. In~\cite[Example~3.6, p.~9 of the journal version]{KP2026}, Connelly's example is described as surjecting onto $S_5$; because the abelianization of $G(C_5;x\mid X_0 X_1^{-1} X_2)$ is $C_5$ (as $1-c+c^2$ has augmentation~$1$), there is no surjection onto $S_5$ (whose abelianization is $C_2$), and the statement should read that the group admits a homomorphism into $S_5$ with image $A_5$ detecting $x\ne 1$. Their conclusion that the extension is proper is unaffected.
\end{remark}

\section{Dihedral transfer and Rothaus's orthogonal sign obstruction}\label{sec:dihedral}

Let $D_{10}=\langle g,h\mid g^5=h^2=1,\ hgh=g^{-1}\rangle$ denote the dihedral group of order~$10$ (written $D_5$ in~\cite[\S5.2]{LO2009}). Following Rothaus~\cite[p.~285]{Rot1976} (also printed in~\cite[Example~3.4]{KP2026}), define
\begin{equation}\label{eq:rothaus-R}
R := -1 + g - g^2 + g^3 + g^4 + h(1 - 2g + g^2) = P + Q h \in \Z D_{10},
\end{equation}
where $P=-1+g-g^2+g^3+g^4\in\Z\langle g\rangle$ and, moving $h$ to the right via $h g^k = g^{-k} h$, $Q=1-2g^{-1}+g^{-2}=1+g^3-2g^4\in\Z\langle g\rangle$.

\begin{lemma}[Transfer to $\Wh(C_5)$ and primitive generators of $\Wh(D_{10})$]\label{lem:d10-transfer}
Both $R$ and $1+h-g$ are units in $\Z D_{10}$. Putting $b:=[R]\in\Wh(D_{10})$, one has $\Wh(D_{10})=\Z b\cong\Z$, $[1+h-g]=b$, and $[u(g)]=2b$. In particular, for the inclusion $C_5\hookrightarrow D_{10}$ ($c\mapsto g$), the trivial extension $(D_{10};x\mid W_g)$ has matrix class $[u(g)]=2b$ and relative torsion $\tau(K,L)=-2b$.
\end{lemma}

\begin{proof}
Lafont and Ortiz~\cite[\S5.2]{LO2009} compute $\Wh(D_{10})\cong\Z$, writing $D_5$ for our group. The calculation uses Magurn's vanishing of $\SK_1$ for finite dihedral groups~\cite{Mag1978} and the rank formula for the Whitehead group of a finite group~\cite[\S5.1]{LO2009}. There are four real classes and three rational classes.

View $\Z D_{10}$ as a free right $\Z\langle g\rangle$-module of rank two with basis $\{1,h\}$. Write $\bar{a}$ for the image of $a\in\Z\langle g\rangle$ under the involution $g\mapsto g^{-1}$. For any $A=P_0+Q_0 h\in\Z D_{10}$ ($P_0,Q_0\in\Z\langle g\rangle$), left multiplication by $A$ sends $1\mapsto P_0 + Q_0 h = 1\cdot P_0 + h\cdot\bar{Q}_0$ and $h\mapsto P_0 h + Q_0 = 1\cdot Q_0 + h\cdot\bar{P}_0$. Its matrix over the commutative ring $\Z\langle g\rangle$ has determinant
\begin{equation}\label{eq:d10-norm}
N(P_0 + Q_0 h) := \det\begin{pmatrix} P_0 & Q_0 \\ \bar{Q}_0 & \bar{P}_0 \end{pmatrix} = P_0\bar{P}_0 - Q_0\bar{Q}_0 \in \Z\langle g\rangle.
\end{equation}
Because $\Z\langle g\rangle$ is commutative, direct expansion in $\Z D_{10}$ shows that
\[
(P_0 + Q_0 h)(\bar{P}_0 - Q_0 h) = P_0\bar{P}_0 - Q_0\bar{Q}_0 = (\bar{P}_0 - Q_0 h)(P_0 + Q_0 h),
\]
so $A\in(\Z D_{10})^\times$ whenever $N(A)\in(\Z\langle g\rangle)^\times$, with explicit two-sided inverse $(\bar{P}_0 - Q_0 h) N(A)^{-1}$. Moreover, restriction of scalars from $\Z D_{10}$ to $\Z\langle g\rangle$ sends trivial units $\pm g^k$ and $\pm g^k h$ to $2\times 2$ signed monomial matrices over $\Z\langle g\rangle$ with determinants $g^kg^{-k}=1$ and $-g^kg^{-k}=-1$, respectively, so~\eqref{eq:d10-norm} computes the transfer homomorphism $\operatorname{trf}:\Wh(D_{10})\to\Wh(\langle g\rangle)$ on $1\times 1$ units.

Evaluating~\eqref{eq:d10-norm} on $R=P+Qh$, on $1+h-g=(1-g)+1\cdot h$, and on $u(g)=u(g)+0\cdot h$, direct expansion in $\Z\langle g\rangle$ gives
\begin{align*}
P\bar{P} &= (-1+g-g^2+g^3+g^4)(-1+g^4-g^3+g^2+g) \\
         &= 5 - 3(g+g^4) + (g^2+g^3), \\
Q\bar{Q} &= (1+g^3-2g^4)(1+g^2-2g) = 6 - 4(g+g^4) + (g^2+g^3).
\end{align*}
Subtracting gives $N(R)=P\bar{P}-Q\bar{Q}=-1+g+g^4=u(g)$, with explicit two-sided inverse
\[
R^{-1} = (\bar{P}-Qh)\,u(g^2) = 1-g-g^2+g^3+g^4+(g+g^2-2g^4)h.
\]
Similarly,
\begin{align*}
N(1+h-g) &= (1-g)(1-g^{-1}) - 1 = 1 - g - g^{-1} = -u(g), \\
N(u(g)) &= u(g)\overline{u(g)} = u(g)^2.
\end{align*}
Thus $R$ and $1+h-g$ are invertible, and $\operatorname{trf}$ sends both $[R]$ and $[1+h-g]$ to $[u(g)]$ (as $[-u(g)]=[u(g)]$) and $[u(g)]$ to $2[u(g)]$. Because $\operatorname{trf}:\Wh(D_{10})\to\Wh(\langle g\rangle)$ is a homomorphism between infinite cyclic groups hitting the generator $[u(g)]$ of Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-inf}, $\operatorname{trf}$ is an isomorphism; hence $b=[R]=[1+h-g]$ generates $\Wh(D_{10})$ and $[u(g)]=2b$.
\end{proof}

To exclude odd multiples of $b$ from $T_2(D_{10})$ (and later over $\Dih(E)$ and $A_5$), we give a self-contained degree proof of Rothaus's orthogonal sign test~\cite{Rot1976,Rot1977}.

\begin{lemma}[Rothaus's $\SO(3)$ sign invariant]\label{lem:rothaus-sign}
Let $G$ be a finitely presentable group and let $\rho:G\to\SO(3)$ be a group homomorphism, extended linearly to ring homomorphisms $M_m(\Z G)\to M_{3m}(\R)$ in $3\times 3$ blocks, and let $\eps:M_m(\Z G)\to M_m(\Z)$ be entrywise augmentation. Then
\begin{equation}\label{eq:rothaus-sign}
s_\rho([A]) := \operatorname{sign}\!\bigl(\det\rho(A)\cdot(\det\eps(A))^3\bigr) \in \{+1,-1\}
\end{equation}
defines a group homomorphism $s_\rho:\Wh(G)\to\{+1,-1\}$ such that $s_\rho(t)=+1$ for every $t\in T_2(G)$.
\end{lemma}

\begin{proof}
For $A\in\GL_m(\Z G)$, $\rho(A)\in\GL_{3m}(\R)$ and $\eps(A)\in\GL_m(\Z)$, so $\det\rho(A)\ne 0$ and $\det\eps(A)\in\{\pm 1\}$. Multiplicativity is clear, stabilization $A\mapsto A\oplus 1$ replaces $\rho(A)$ by $\rho(A)\oplus I_3$ and $\eps(A)$ by $\eps(A)\oplus 1$, and elementary transvections $I_m + a E_{ij}$ ($i\ne j$) map to block-triangular matrices of determinant~$+1$ under both $\rho$ and $\eps$. For trivial units, $g\in G$ has $\det\rho(g)=+1$ (since $\rho(g)\in\SO(3)$) and $\eps(g)=+1$, whereas $-1\in\Z G$ has $\det\rho(-1)=\det(-I_3)=(-1)^3=-1$ and $(\eps(-1))^3=(-1)^3=-1$, whose product is $+1$. Thus $s_\rho:\Wh(G)\to\{+1,-1\}$ is well defined, and $s_\rho(-[A])=s_\rho([A])^{-1}=s_\rho([A])$.

Now suppose $t=-[A(\mathcal{P})]\in T_2(G)$ arises from a trivial admissible relative presentation $\mathcal{P}=(G;x_1,\ldots,x_m\mid r_1,\ldots,r_m)$. Define a smooth word map $F_{\mathcal{P}}:\SO(3)^m\to\SO(3)^m$ by evaluating the $m$ words $r_1,\ldots,r_m\in G*F_m$ with constants in $G$ fixed via $\rho$ and variables $(B_1,\ldots,B_m)\in\SO(3)^m$. Because $r_i\in\ker(G*F_m\to G)$, we have $F_{\mathcal{P}}(I_3,\ldots,I_3)=(I_3,\ldots,I_3)$. Moreover, any preimage $(B_1,\ldots,B_m)\in F_{\mathcal{P}}^{-1}(I_3,\ldots,I_3)$ defines a homomorphism $\tilde{\rho}:G(\mathcal{P})\to\SO(3)$ satisfying $\tilde{\rho}\circ\bar{\iota}=\rho$ and $\tilde{\rho}(x_j)=B_j$. Because $\mathcal{P}$ is trivial with respect to the prescribed splitting, $\bar{\iota}:G\to G(\mathcal{P})$ is an isomorphism with inverse $\bar{\pi}$, forcing $\tilde{\rho}=\rho\circ\bar{\pi}$ and hence $B_j=\rho(\bar{\pi}(x_j))=I_3$ for every $1\le j\le m$. Thus $(I_3,\ldots,I_3)$ is the \emph{unique} preimage of $(I_3,\ldots,I_3)$ under $F_{\mathcal{P}}$.

Identify the Lie algebra $\mathfrak{so}(3)=T_{I_3}\SO(3)$ with $\R^3$ via the standard cross-product isomorphism, under which the adjoint action $\Ad(O)$ of every $O\in\SO(3)$ coincides with the defining matrix $O$ on $\R^3$. Since the differential of $B\mapsto O B^{\pm 1} O^{-1}$ at $B=I_3$ is $\pm\Ad(O)=\pm O$ and each prefix of $r_i$ ending after a complete conjugate factor evaluates to $I_3$ at $(I_3,\ldots,I_3)$, the differential $(dF_{\mathcal{P}})_{(I_3,\ldots,I_3)}:(\R^3)^m\to(\R^3)^m$ in $3\times 3$ blocks is $\rho(A(\mathcal{P}))\in\GL_{3m}(\R)$. Invertibility makes $(I_3,\ldots,I_3)$ a regular value with a single preimage, so the oriented smooth mapping degree of $F_{\mathcal{P}}$ equals $\operatorname{sign}(\det\rho(A(\mathcal{P})))$.

On the other hand, because $\SO(3)$ is path-connected, choosing paths from each $\rho(g_{i,s})$ occurring in $r_1,\ldots,r_m$ to $I_3$ in $\SO(3)$ homotopes $F_{\mathcal{P}}$ to the pure word map $\bar{F}:\SO(3)^m\to\SO(3)^m$ whose $i$-th coordinate multiplies $B_{j(i,s)}^{\eps_{i,s}}$ without constants. In rational cohomology, $H^*(\SO(3);\Q)\cong\Lambda(e_3)$ is exterior on one primitive degree-$3$ generator $e_3$ ($\mu^*(e_3)=e_3\otimes 1 + 1\otimes e_3$, $\mathrm{inv}^*(e_3)=-e_3$). By the K\"unneth theorem, $H^*(\SO(3)^m;\Q)\cong\Lambda(p_1^* e_3,\ldots,p_m^* e_3)$ where $p_j:\SO(3)^m\to\SO(3)$ is the $j$-th projection, and $\bar{F}^*(p_i^* e_3)=\sum_{j=1}^m \eps(A_{ij})\,p_j^* e_3$. Because the generators $p_j^* e_3$ have odd degree~$3$, taking their exterior product in top degree~$3m$ yields $\bar{F}^*(p_1^* e_3\wedge\cdots\wedge p_m^* e_3)=\det\eps(A(\mathcal{P}))\,p_1^* e_3\wedge\cdots\wedge p_m^* e_3$. Thus $\deg(F_{\mathcal{P}})=\deg(\bar{F})=\det\eps(A(\mathcal{P}))\in\{\pm 1\}$, so $\operatorname{sign}(\det\rho(A(\mathcal{P})))=\det\eps(A(\mathcal{P}))=(\det\eps(A(\mathcal{P})))^3$, giving $s_\rho(t)=+1$.
\end{proof}

\begin{proposition}[Complete relative dimension classification on $D_{10}$]\label{prop:d10-class}
For $D_{10}=\langle g,h\mid g^5=h^2=1,\ hgh=g^{-1}\rangle$ and $b=[R]\in\Wh(D_{10})$, one has $T_2(D_{10})=2\Wh(D_{10})=2\Z b$. Explicitly, $d_{D_{10}}(0)=0$, $d_{D_{10}}(2kb)=2$ with a one-pair realization for every $k\in\Z\setminus\{0\}$, and $d_{D_{10}}((2k+1)b)=3$ for every $k\in\Z$.
\end{proposition}

\begin{proof}
Define $\rho:D_{10}\to\SO(3)$ by sending $g$ to rotation through $2\pi/5$ about the vertical $z$-axis and $h$ to the half-turn ($\pi$-rotation) about the horizontal $x$-axis. On the vertical axis $\R e_z$, $g$ acts by $+1$ and $h$ acts by $-1$, so $R$ acts on $\R e_z$ by $(-1+1-1+1+1)-1(1-2+1)=+1$. On the horizontal plane $\R^2$, $\{e_x,e_y\}$ realizes the two-dimensional dihedral reflection action, on which $\det_{\R^2}\rho(R)$ equals the complex value $N(R)(\zeta)=u(\zeta)=-\varphi^{-2}$ (and replacing $2\pi/5$ by $4\pi/5$ gives $u(\zeta^2)=-\varphi^2<0$). Since $\eps(R)=1+0=1$, Lemma~\ref{lem:rothaus-sign} gives $s_\rho(b)=\operatorname{sign}(-\varphi^{-2})=-1$, whence $s_\rho(mb)=(-1)^m$. Every odd multiple $(2k+1)b$ therefore has $s_\rho((2k+1)b)=-1$ and $d_{D_{10}}((2k+1)b)=3$, whereas every even multiple $2kb=k[u(g)]$ lies in $U_5(D_{10})$ by Lemma~\ref{lem:d10-transfer} and admits a one-pair realization by Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}.
\end{proof}

\section{Elementary abelian, generalized dihedral, and icosahedral classifications}\label{sec:higher-rank}

We now pass to arbitrary finite elementary abelian $5$-groups $E=(C_5)^r$ ($r\ge 1$), their generalized dihedral extensions $\Dih(E)=E\rtimes\langle h\rangle$, and $A_5$. When $r\ge 3$, $\SK_1(\Z E)$ is nontrivial, so a rational rank count alone would miss potential $5$-torsion obstructions; we therefore establish the exact equivariant action of group inversion on $\SK_1(\Z E)$.

\begin{lemma}[Unit basis and inversion action on $\SK_1$ for elementary abelian $5$-groups]\label{lem:elementary}
Let $E=(C_5)^r$ with $r\ge 1$, and put $N_r:=(5^r-1)/4$.
\begin{enumerate}
\item\label{itm:elem-units} Determinant splits $\Wh(E)$ as $\bigl((\Z E)^\times/\{\pm e:e\in E\}\bigr)\oplus\SK_1(\Z E)$, and the unit summand $(\Z E)^\times/\{\pm e:e\in E\}$ is free abelian of rank $N_r$ with basis $\{[u(c_L)]\}_{L}$, one generator $c_L$ chosen on each cyclic subgroup $L\le E$ of order~$5$.
\item\label{itm:elem-sk1} The determinant kernel $\SK_1(\Z E)$ is an elementary abelian $5$-group of $\F_5$-dimension $N_r-\binom{r+4}{5}$ (in particular $\SK_1(\Z E)=0$ for $r\in\{1,2\}$ and $\dim_{\F_5}\SK_1(\Z[(C_5)^3])=10$) on which the automorphism $\tau:E\to E$ given by $\tau(a)=a^{-1}$ acts by negation ($x\mapsto -x$ in additive notation).
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\Z E$ is commutative, $\det:K_1(\Z E)\to(\Z E)^\times$ splits via $1\times 1$ matrices, inducing the direct-sum decomposition of $\Wh(E)$. The prime $5$ is regular by the Bernoulli criterion ($B_2=1/6$ is the only relevant number), so Hoechsmann's unit theorem~\cite[pp.~253--254]{Hoe1987}, also stated in~\cite[p.~279]{Hoe2002}, implies that every unit in $(\Z E)^\times$ is a product of units supported on cyclic subgroups $L\le E$ of order~$5$. By Lemma~\ref{lem:nonzero-wh}, each of the $N_r$ cyclic lines $L\le E$ contributes the single generator $[u(c_L)]$ modulo $\{\pm e:e\in E\}$ (note $u(c_L^{-1})=u(c_L)$ and $[u(c_L^2)]=-[u(c_L)]$). Moreover, $(\Z E)^\times/\{\pm e:e\in E\}$ is torsion-free: if $v=\sum_{e\in E} a_e e\in(\Z E)^\times$ ($a_e\in\Z$) satisfies $v^m=\pm e_0$ for some $m\ge 1$ and $e_0\in E$, then $|\chi(v)|^m=1$ and hence $\chi(v\bar{v})=|\chi(v)|^2=1$ for every complex character $\chi:E\to\CC^\times$, where $\bar{v}=\sum_{e\in E} a_e e^{-1}$; character orthogonality forces $v\bar{v}=1$ in $\Z E$, whose identity coefficient $\sum_{e\in E} a_e^2=1$ forces $v\in\{\pm e:e\in E\}$. By Bass's rank formula~\cite[Lemma~3.3]{BR2019}, the free rank of $\Wh(E)$ is $N_r$. The determinant kernel is finite by~\cite[Theorem~3.7]{BR2019}, so the unit summand has the same rank. A generating set of size $N_r$ in a torsion-free abelian group of rank $N_r$ is necessarily a free $\Z$-basis, proving~\eqref{itm:elem-units}.

For~\eqref{itm:elem-sk1}, $\Q E\cong\Q\times\prod_{\Lambda}\Q(\zeta_5)$ is a product of $1+N_r$ fields indexed by the trivial character and the $N_r$ cyclic quotients of $E$ of order~$5$, with maximal $\Z$-order $B=\Z\times\prod_{\Lambda}\Z[\zeta_5]$ ($\zeta_5=e^{2\pi i/5}$). The rational determinant on this product shows that the kernel of $K_1(\Z E)\to K_1(\Q E)$ equals the integral determinant kernel. We spell out the equivariant part of the conductor argument of Alperin, Dennis and Stein~\cite[\S\S1--2 and Appendix~A]{ADS1985}. Write $A=\Z E$.
\begin{itemize}
\item Each projection from $A$ to a single factor of $B$ is onto. Use augmentation on the first factor and evaluate a character onto the fifth roots of unity on each cyclotomic factor.
\item For $y\in B$, the coefficient of $a\in E$ in $5^r y$ is the sum of the integer coordinate of $y$ and the field traces of $y_\Lambda\chi_\Lambda(a)^{-1}$, with one chosen character $\chi_\Lambda$ per nontrivial orbit. This follows by character inversion. All these traces are integers, so $5^r B\subseteq A$. Fix $k\ge\max(2,r)$. The ideal $I=5^k B$ of both orders is invariant under $\tau$, which fixes the rational coordinate and conjugates each cyclotomic coordinate.
\item After stabilization, write $\SK_1(A,I)=\SL(A,I)/\mathrm{E}(A,I)$, using matrices congruent to the identity and the normal closure in the elementary group of transvections with entries in $I$. Then
\[
\SK_1(B,I)\ \xleftarrow{\ \sim\ }\ \SK_1(A,I)\ \twoheadrightarrow\ \SK_1(A).
\]
Indeed the two congruence subgroups agree, since all entries of a matrix minus the identity lie in $I$. The relative elementary subgroups agree as well. Split a transvection with entry in $I$ as a product of transvections supported on individual factors. To conjugate one of them by an elementary product over $B$, lift that product on its supporting factor to an elementary product over $A$ by the first item. On every other factor the conjugated transvection remains the identity. This proves the reverse inclusion of the relative elementary groups. Finally $A/I$ is finite, hence a product of local rings, so every determinant-one matrix modulo $I$ is elementary after stabilization by Gaussian elimination. Lift those transvections to $A$ to obtain the right-hand surjection. Both arrows commute with $\tau$, as does the inverse of the isomorphism. Compare~\cite[(4.7), (4.12)]{BMS1967}.
\end{itemize}
Now $\SK_1(B,5^k B)\cong\SK_1(\Z,5^k\Z)\times\prod_{\Lambda}\SK_1(\Z[\zeta_5],5^k\Z[\zeta_5])$. On the totally real factor $\Z$, $\SK_1(\Z,5^k\Z)=0$. On each cyclotomic factor $\mathcal{O}=\Z[\zeta_5]$, $5\mathcal{O}=\mathfrak{p}^4$ with $\mathfrak{p}=(1-\zeta_5)$ and $k\ge 2$, so the valuation formula of~\cite[Theorems~3.6 and~4.1, Corollaries~4.2--4.3]{BMS1967} gives exponent $\min(1,\lfloor k-1/4\rfloor)=1$ at the prime~$5$ and $0$ at all primes $q\ne 5$ (the ideal has valuation zero there). Hence the canonical fifth-power residue symbol identifies $\SK_1(\Z[\zeta_5],5^k\Z[\zeta_5])\xrightarrow{\sim}\mu_5$. On each factor $\Z[\zeta_5]$, $\tau$ acts as complex conjugation $\sigma:\zeta_5\mapsto\zeta_5^{-1}$, which sends every defining residue congruence in $\mathcal{O}$ to its complex conjugate and therefore sends the fifth-power residue symbol to its multiplicative inverse $\eta\mapsto\eta^{-1}$ in $\mu_5$. Consequently $\SK_1(B,5^k B)\cong(\mu_5)^{N_r}$ is an elementary abelian $5$-group on which $\tau$ acts by negation, and the same holds on its $\tau$-equivariant quotient $\SK_1(\Z E)$. Its exact $\F_5$-dimension $N_r-\binom{r+4}{5}$ is proved by Alperin, Dennis, Oliver, and Stein~\cite[Theorem~2.4]{ADOS1987} and recalled in~\cite[Theorem~3.7]{BR2019}.
\end{proof}

To pass from abelian and order-ten subgroups to $\Dih(E)$ and $A_5$, we use integral Swan induction. Recall that a finite group $H$ is \emph{hyperelementary} if it sits in an extension $1\to C\to H\to P\to 1$ with $C$ cyclic normal in $H$ and $P$ a finite $p$-group for some prime~$p$.

\begin{lemma}[Generation of $\Wh(G)$ by hyperelementary subgroups]\label{lem:swan}
For every finite group $G$, the Whitehead group $\Wh(G)$ is generated by the images $(i_H)_*(\Wh(H))$ of the inclusions $i_H:H\hookrightarrow G$ as $H$ ranges over all hyperelementary subgroups of $G$.
\end{lemma}

\begin{proof}
Let $G_0^{\Z}(G)$ denote the Swan ring of finitely generated $\Z$-free left $\Z G$-modules (lattices) modulo short exact sequences. By Swan's induction theorem~\cite{Swa1960}, in the integral formulation of Bartels and L\"uck~\cite[Theorem~5.1(i), arXiv version~3]{BL2012}, the trivial lattice $\Z$ satisfies
\begin{equation}\label{eq:swan-decomp}
[\Z] = \sum_{s=1}^N c_s\,\bigl[\Ind_{H_s}^G(M_s)\bigr] \quad\text{in } G_0^{\Z}(G),
\end{equation}
where $c_s\in\Z$, each $H_s\le G$ is hyperelementary, and $M_s$ is a $\Z H_s$-lattice.

For any finite group $\Gamma$, any finitely generated free left $\Z\Gamma$-module $F=(\Z\Gamma)^n$, any $\Z\Gamma$-automorphism $\alpha\in\Aut_{\Z\Gamma}(F)$, and any $\Z\Gamma$-lattice $M$, equip $F\otimes_{\Z} M$ with the diagonal left $\Gamma$-action $\gamma\cdot(f\otimes m):=(\gamma f)\otimes(\gamma m)$. Because $\Z\Gamma\otimes_{\Z} M\xrightarrow{\sim}\Z\Gamma\otimes_{\Z} M_{\mathrm{triv}}\cong(\Z\Gamma)^{\operatorname{rk}_{\Z} M}$ via $g\otimes m\mapsto g\otimes(g^{-1}m)$ ($g\in\Gamma$), $F\otimes_{\Z} M$ is a finitely generated free left $\Z\Gamma$-module, and $\alpha\otimes_{\Z}\id_M$ is a $\Z\Gamma$-automorphism because $(\alpha\otimes\id_M)(\gamma f\otimes\gamma m)=\alpha(\gamma f)\otimes\gamma m = \gamma\alpha(f)\otimes\gamma m = \gamma\cdot(\alpha(f)\otimes m)$. Moreover, for any short exact sequence $0\to M'\to M\to M''\to 0$ of $\Z\Gamma$-lattices (which splits over $\Z$), $0\to F\otimes_{\Z} M'\to F\otimes_{\Z} M\to F\otimes_{\Z} M''\to 0$ is a short exact sequence of finitely generated free $\Z\Gamma$-modules, so choosing bases makes $\alpha\otimes\id_M$ block-triangular with diagonal blocks $\alpha\otimes\id_{M'}$ and $\alpha\otimes\id_{M''}$, giving $[\alpha\otimes\id_M]=[\alpha\otimes\id_{M'}]+[\alpha\otimes\id_{M''}]$ in $K_1(\Z\Gamma)$. For fixed $M$, tensoring carries stabilization to stabilization by an identity block and an elementary transvection to a block transvection, which is a product of elementary matrices. Tensor associativity and the trivial lattice supply the module axioms. Thus $([\alpha],[M])\mapsto[\alpha\otimes_{\Z}\id_M]$ makes $K_1(\Z\Gamma)$ a module over $G_0^{\Z}(\Gamma)$.

For $H\le G$ and a $\Z H$-lattice $M_H$, Frobenius reciprocity gives a natural $\Z G$-module isomorphism
\begin{align*}
\Psi &: F\otimes_{\Z}(\Z G\otimes_{\Z H} M_H) \xrightarrow{\;\sim\;} \Z G\otimes_{\Z H}\bigl(\Res_H^G(F)\otimes_{\Z} M_H\bigr), \\
\Psi\bigl(f\otimes(g\otimes_H m)\bigr) &:= g\otimes_H\bigl((g^{-1}f)\otimes m\bigr),
\end{align*}
with inverse $g\otimes_H(f'\otimes m)\mapsto(gf')\otimes(g\otimes_H m)$, intertwining $\alpha\otimes_{\Z}\id_{\Ind_H^G(M_H)}$ with $\id_{\Z G}\otimes_{\Z H}(\Res_H^G(\alpha)\otimes_{\Z}\id_{M_H})$. Consequently $[\alpha\otimes_{\Z}\id_{\Ind_H^G(M_H)}]=(i_H)_*[\Res_H^G(\alpha)\otimes_{\Z}\id_{M_H}]$ in $K_1(\Z G)$. Evaluating on~\eqref{eq:swan-decomp} expresses every $[\alpha]=[\alpha\otimes_{\Z}\id_{\Z}]\in K_1(\Z G)$ as a $\Z$-linear combination of classes induced from $K_1(\Z H_s)$, and passing to $\Wh(G)$ proves the lemma since $i_{H_s}$ carries $\pm H_s$ into $\pm G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~\eqref{itm:main-c5} combines Corollary~\ref{cor:refute-cohen}, Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-inf}, Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}, and Proposition~\ref{prop:min-five}. Part~\eqref{itm:main-elem} follows from Lemma~\ref{lem:elementary} and Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}: the entire unit summand of $\Wh(E)$ lies in $U_5(E)\subseteq T_2(E)$ with one-pair realizations, and because $\SK_1(\Z E)$ is killed by~$5$ while $U_5(E)=-U_5(E)$ is a subgroup, $5\Wh(E)\subseteq U_5(E)\subseteq T_2(E)$ (and $T_2(E)$, being an additive submonoid of $\Wh(E)$ containing the full free quotient $U_5(E)$ with finite-group quotient $\Wh(E)/U_5(E)\cong\SK_1(\Z E)$, is automatically closed under negation because every submonoid of a finite group containing~$0$ is a subgroup). When $r\in\{1,2\}$, $\SK_1(\Z E)=0$ gives $T_2(E)=U_5(E)=\Wh(E)$.

For part~\eqref{itm:main-dih-a5}, consider first $G=\Dih(E)=E\rtimes\langle h\rangle$ with $E=(C_5)^r$, $r\ge 1$. Let $H\le G$ be any hyperelementary subgroup and choose a cyclic normal $C$ with prime-power quotient (including the trivial quotient). If $H\le E$, then $H$ is an elementary abelian $5$-group. Suppose $H\not\le E$; then $[H:H\cap E]=2$ and $H=(H\cap E)\rtimes\langle a_0 h\rangle$ for some $a_0\in E$. Every element $a h\in G\setminus E$ ($a\in E$) satisfies $(ah)^2=a a^{-1}=1$, so $C$ has either $C\not\le E$ and $|C|=2$, or $C\le H\cap E$ and $|C|\in\{1,5\}$. In the first case, $C=\langle a_1 h\rangle$; for every $x\in H\cap E$, $x(a_1 h)x^{-1}=x^2 a_1 h$, which lies in $C$ only when $x^2=1$, hence $x=1$ (as $|E|=5^r$ is odd), forcing $H\cap E=\{1\}$ and $H\cong C_2$. In the second case, $|H/C|=2\cdot 5^{\dim_{\F_5}(H\cap E)-\dim_{\F_5} C}$, which can be a prime power only when $\dim_{\F_5}(H\cap E)-\dim_{\F_5} C=0$, forcing $\dim_{\F_5}(H\cap E)\le 1$ and hence $H\cong C_2$ or $H\cong D_{10}$.

Next examine the images of these hyperelementary subgroups in $\Wh(G)$:
\begin{itemize}
\item For $H\cong C_2$, $\Wh(C_2)=0$~\cite[Example~1.1.6(2)]{DGM2013}.
\item For $E\hookrightarrow G$, conjugation by $h\in G$ is an inner automorphism of $G$ (which acts as the identity on $\Wh(G)$) restricting on $E$ to $\tau(a)=a^{-1}$. By Lemma~\ref{lem:elementary}\eqref{itm:elem-sk1}, $\tau$ acts by $-1$ on $\SK_1(\Z E)$, so every $x\in\SK_1(\Z E)$ has image $\bar{x}\in\Wh(G)$ satisfying $\bar{x}=-\bar{x}$, i.e.\ $2\bar{x}=0$, together with $5\bar{x}=0$, whence $\bar{x}=5\bar{x}-2(2\bar{x})=0$. Thus $E\hookrightarrow G$ annihilates $\SK_1(\Z E)$ and maps the unit basis to $\{[u(c_L)]\}_{L}$.
\item Every subgroup $H\le G$ isomorphic to $D_{10}$ has the form $\langle c_L, a_0 h\rangle$ for one of the $N_r$ lines $L\le E$ and some $a_0\in E$. Putting $e:=a_0^3\in E$ gives $e^2=a_0^6=a_0$, so $e h e^{-1}=e^2 h=a_0 h$ while $e c_L e^{-1}=c_L$ (as $E$ is abelian). Hence $e\langle c_L,h\rangle e^{-1}=H$, and inner conjugation identifies the image of $\Wh(H)$ in $\Wh(G)$ with that of $\langle c_L,h\rangle\cong D_{10}$.
\end{itemize}
By Lemma~\ref{lem:d10-transfer} and Lemma~\ref{lem:swan}, setting $b_L:=[R(c_L,h)]\in\Wh(G)$ for each of the $N_r=(5^r-1)/4$ lines $L\le E$, the classes $\{b_L\}_{L}$ generate $\Wh(G)$ and satisfy $2b_L=[u(c_L)]$.

To prove linear independence of $\{b_L\}_{L}$ and determine $T_2(G)$, choose one nonzero $\F_5$-linear form $f:E\to\F_5$ on each of the $N_r$ lines in the dual space $\Hom(E,\F_5)$. Each such $f$ defines a group homomorphism $q_f:G\to D_{10}$ by $q_f(a)=g^{f(a)}$ ($a\in E$) and $q_f(h)=h$. Let us evaluate $(q_f)_*(b_L)\in\Wh(D_{10})=\Z b$:
\begin{itemize}
\item if $f(c_L)=0$ in $\F_5$, then $q_f(c_L)=1$, and substituting $g=1$ in~\eqref{eq:rothaus-R} gives $R(1,h)=(-1+1-1+1+1)+h(1-2+1)=1$, so $(q_f)_*(b_L)=0$;
\item if $f(c_L)\equiv\pm 1\pmod 5$, then $q_f(c_L)=g^{\pm 1}$; since $h R(g,h) h^{-1}=R(g^{-1},h)$, we have $(q_f)_*(b_L)=[R(g,h)]=+b$;
\item if $f(c_L)\equiv\pm 2\pmod 5$, then $2(q_f)_*(b_L)=(q_f)_*(2b_L)=[u(g^{\pm 2})]=[u(g)^{-1}]=-[u(g)]=-2b$ in the torsion-free group $\Wh(D_{10})=\Z b$, forcing $(q_f)_*(b_L)=-b$.
\end{itemize}
In all cases $(q_f)_*(b_L)=S_{f,L}\,b$, where $S=(S_{f,L})$ is the $N_r\times N_r$ integer matrix of Legendre symbols $S_{f,L}:=\bigl(\frac{f(c_L)}{5}\bigr)\in\{0,+1,-1\}$. Because $\bigl(\frac{\lambda x}{5}\bigr)\bigl(\frac{\lambda y}{5}\bigr)=\bigl(\frac{x}{5}\bigr)\bigl(\frac{y}{5}\bigr)$ for every $\lambda\in\F_5^\times$ and $\bigl(\frac{0}{5}\bigr)=0$, summing over the $N_r$ lines $L\le E$ is $\frac{1}{4}$ of the sum over all $v\in E$:
\begin{equation}\label{eq:gram-orthogonality}
(S S^{\mathsf{T}})_{f_1,f_2}
= \tfrac{1}{4}\sum_{v\in E}\left(\frac{f_1(v)}{5}\right)\!\left(\frac{f_2(v)}{5}\right)
= \begin{cases}
5^{r-1}, & f_1 = f_2, \\
0, & f_1 \ne f_2,
\end{cases}
\end{equation}
using surjectivity of $f_1:E\twoheadrightarrow\F_5$ when $f_1=f_2$ and surjectivity of $(f_1,f_2):E\twoheadrightarrow\F_5^2$ (giving $\tfrac{1}{4}\,5^{r-2}\bigl(\sum_{x\in\F_5}(\frac{x}{5})\bigr)^2=0$) when $f_1,f_2$ span distinct dual lines. Thus $S S^{\mathsf{T}}=5^{r-1}I_{N_r}$. In particular $(\det S)^2=5^{(r-1)N_r}\ne 0$ is odd, so $S$ is nonsingular over $\Q$ and $\{b_L\}_{L}$ is a free $\Z$-basis of $\Wh(G)$. Moreover, composing $q_f$ with the dihedral rotation representation $\rho:D_{10}\to\SO(3)$ of Proposition~\ref{prop:d10-class} evaluates $s_{\rho\circ q_f}\bigl(\sum_L n_L b_L\bigr)=(-1)^{\sum_L B_{f,L} n_L}$, where $B_{f,L}:=\mathbf{1}_{\{f(c_L)\ne 0\}}\equiv S_{f,L}\pmod 2$. Reducing~\eqref{eq:gram-orthogonality} modulo~$2$ gives $B B^{\mathsf{T}}\equiv I_{N_r}\pmod 2$, so $B\in\GL_{N_r}(\F_2)$. By Lemma~\ref{lem:rothaus-sign}, any class $\sum_L n_L b_L\in T_2(G)$ satisfies $B n\equiv 0\pmod 2$, hence $n_L\equiv 0\pmod 2$ for every $L$. Conversely, every even class $\sum_L 2m_L b_L=\sum_L m_L[u(c_L)]$ lies in $U_5(G)$ and admits a one-pair realization by Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}, proving $T_2(\Dih(E))=2\Wh(\Dih(E))$.

Finally, take $G=A_5$ of order~$60$. Every nontrivial element of $A_5$ is a double transposition (order~$2$), a $3$-cycle (order~$3$), or a $5$-cycle (order~$5$), so every nontrivial cyclic subgroup $C\le A_5$ has prime order $2$, $3$, or $5$. Hence each hyperelementary $H\le A_5$ with cyclic normal subgroup $C$ and prime-power quotient either has trivial $C$ ($C=1$, so $H$ is a $p$-group contained in a Sylow subgroup $C_2\times C_2$, $C_3$, or $C_5$) or lies in $N_{A_5}(C)$ for $|C|\in\{2,3,5\}$. Counting conjugacy classes in $A_5$ ($15$ involutions, $10$ subgroups of order~$3$, and $6$ Sylow $5$-subgroups) gives $|N_{A_5}(C)|=4,6,10$ respectively, with $N_{A_5}(\langle(1\,2)(3\,4)\rangle)\cong C_2\times C_2$, $N_{A_5}(\langle(1\,2\,3)\rangle)=\langle(1\,2\,3),(1\,2)(4\,5)\rangle\cong S_3$, and $N_{A_5}(\langle(1\,2\,3\,4\,5)\rangle)=\langle(1\,2\,3\,4\,5),(2\,5)(3\,4)\rangle\cong D_{10}$. Now $\Wh(C_2\times C_2)=0$ (rational characters, torsion-free unit quotient as in Lemma~\ref{lem:elementary}\eqref{itm:elem-units}, and $\SK_1(\Z[C_2^2])=0$ by~\cite[Corollary~4.13]{BMS1967}) and $\Wh(S_3)=0$ (rational characters and $\SK_1(\Z S_3)=0$ by~\cite{Mag1978}, as in~\cite[\S5.2]{LO2009}; likewise $\Wh(C_3)=0$ by the rank formula and~\cite[Proposition~4.14]{BMS1967}). Since all six subgroups of $A_5$ isomorphic to $D_{10}$ are conjugate (their order-$5$ cores are Sylow $5$-subgroups), Lemma~\ref{lem:swan} implies that $\Wh(A_5)$ is cyclic, generated by the image $\bar{b}:=j_*(b)$ under $j:D_{10}\hookrightarrow A_5$. Under the icosahedral rotation embedding $\rho_{\mathrm{ico}}:A_5\hookrightarrow\SO(3)$, $\rho_{\mathrm{ico}}(g)$ is an order-$5$ rotation through $\pm 2\pi/5$ or $\pm 4\pi/5$ about an axis $\ell\subset\R^3$ and $\rho_{\mathrm{ico}}(h)$ is an involution satisfying $\rho_{\mathrm{ico}}(h)\rho_{\mathrm{ico}}(g)\rho_{\mathrm{ico}}(h)^{-1}=\rho_{\mathrm{ico}}(g)^{-1}$, hence a half-turn about an axis perpendicular to $\ell$. Thus $\rho_{\mathrm{ico}}\circ j$ is conjugate in $\mathrm{O}(3)$ (and indeed in $\SO(3)$ up to replacing $g$ by $g^{\pm 1}$ or $g^{\pm 2}$) to one of the two dihedral representations in Proposition~\ref{prop:d10-class}, giving $\det\rho_{\mathrm{ico}}(R)\in\{-\varphi^{-2},-\varphi^2\}$. As $|\det\rho_{\mathrm{ico}}(R)|=\varphi^{\pm 2}\ne 1$, $\bar{b}$ has infinite order and $\Wh(A_5)=\Z\bar{b}\cong\Z$. Lemma~\ref{lem:rothaus-sign} gives $s_{\rho_{\mathrm{ico}}}(\bar{b})=-1$, excluding all odd multiples from $T_2(A_5)$, while $2\bar{b}=j_*([u(g)])$ and all even multiples $2k\bar{b}\in U_5(A_5)$ admit one-pair realizations by Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}.
\end{proof}

\begin{remark}[Remaining determinant-kernel question for $E=(C_5)^r$, $r\ge 3$]\label{rem:elem-r3}
When $r\ge 3$, $\SK_1(\Z E)$ is nonzero (at $r=3$, $\dim_{\F_5}\SK_1(\Z[(C_5)^3])=31-21=10$). Because every representative of a class in the $\SK_1(\Z E)$ summand of $\Wh(E)$ has determinant in $\{\pm e:e\in E\}$ while $1\times 1$ matrices over $\Z E$ equal their own determinants, no nonzero class in $\SK_1(\Z E)$ can be realized by a single generator--relator pair ($m=1$). Whether nonzero classes in $\SK_1(\Z E)$ admit multi-pair ($m\ge 2$) relative two-dimensional realizations---that is, where $T_2(E)$ lies between $U_5(E)\supset 5\Wh(E)$ and $\Wh(E)$ for $r\ge 3$---remains open here.
\end{remark}

\section{Smooth \texorpdfstring{$h$}{h}-cobordisms and fixed-base presentations}\label{sec:geometry}

\begin{proof}[Proof of Theorem~\ref{thm:handles}]
Let $M$ be a compact, connected, orientable smooth $d$-manifold ($d\ge 4$) with $G=\pi_1(M,*)$, and let $t\in U_5(G)$. If $t=0$, the product cobordism $W=M\times[0,1]$ uses zero relative handles and has $\tau(W,M)=0$. Assume $t\ne 0$. By Lemma~\ref{lem:comp}\eqref{itm:comp-subgrp}, there is a one-pair trivial admissible presentation $\mathcal{P}=(G;x\mid r(x))$ with $r(x)\in\ker(G*\langle x\rangle\to G)$, $\ncl{r(x)}_{G*\langle x\rangle}=\ncl{x}_{G*\langle x\rangle}$, and $-[A(r)]=t\in\Wh(G)$.

Attach one orientable $(d+1)$-dimensional $1$-handle $h^1\cong D^1\times D^d$ to the interior $\operatorname{int}(M)\times\{1\}$ of the upper end of $M\times[0,1]$, away from $\partial M\times\{1\}$. Its upper boundary $M_1$ is an orientable smooth $d$-manifold ($\operatorname{int}(M_1)\cong\operatorname{int}(M)\#(S^1\times S^{d-1})$) with $\pi_1(M_1,*)\cong G*\langle x\rangle$. By the collar theorem we may take the basepoint and a loop for $r(x)$ in the interior. Since $2\dim S^1<d$, general position gives a smoothly embedded representative $\gamma$ in its free homotopy class. Choosing a path from the basepoint to $\gamma$ fixes the conjugacy ambiguity, which in any case changes the projected row only by a trivial unit. Because $M_1$ and $S^1$ are orientable, the normal bundle of $\gamma$ in $M_1$ is an orientable real vector bundle of rank $d-1$ over $S^1$, hence trivial ($\pi_0(\SO(d-1))=0$). Choosing a smooth framing $\gamma\times D^{d-1}\hookrightarrow\operatorname{int}(M_1)$ and attaching a $(d+1)$-dimensional $2$-handle $h^2\cong D^2\times D^{d-1}$ produces a compact orientable smooth $(d+1)$-manifold $W=(M\times[0,1])\cup h^1\cup h^2$ with $\partial W = M \cup (\partial M\times[0,1]) \cup \partial_+ W$.

We use the simple homotopy type of the handle filtration, as in the proof of~\cite[Corollary~2]{CR2001}. A handle $D^i\times D^{d+1-i}$ collapses relative to its attaching region onto that region together with $D^i\times\{0\}$, by a product subdivision and collapse of the second disc. At each stage we carry the next attaching map through the previous collapse. This preserves simple type relative to the lower end, since replacing an attaching map by a homotopic map is a simple change (attach the cell times an interval along its side and collapse to either end). Starting with the product collar, we obtain a simple equivalence relative to $M$ with the pair formed by adding a $1$-cell $x$ and a $2$-cell along $r(x)$. The inclusion from the upper end after the first handle induces the stated free-product identification because the dual handle has index $d$. Since $\mathcal{P}$ is trivial and admissible, $M\hookrightarrow W$ induces an isomorphism $G\xrightarrow{\sim}\pi_1(W,*)$ and has contractible relative cellular model $0\to\Z G\xrightarrow{\cdot A(r)}\Z G\to 0$ in degrees $2,1$, so $M\hookrightarrow W$ is a homotopy equivalence with $\tau(W,M)=-[A(r)]=t$. Turning the handle decomposition upside down, $W$ is built from $\partial_+ W\times[0,1]$ by attaching one $(d-1)$-handle (dual to $h^2$) and one $d$-handle (dual to $h^1$). Because $d\ge 4$, both dual handle indices satisfy $d-1\ge 3$ and $d\ge 4$, so attaching them does not alter $\pi_1$; thus $\partial_+ W\hookrightarrow W$ induces an isomorphism $\pi_1(\partial_+ W)\xrightarrow{\sim}\pi_1(W)\cong G$. The vertical boundary is a product. In the dual handle complex the incidence numbers are the same intersections with the roles of attaching and belt spheres interchanged and the group paths reversed. Thus up to signs and lifts the dual differential in degrees $d,d-1$ is the conjugate transpose of $A(r)$ for the involution $g\mapsto g^{-1}$. It is invertible over $\Z G$ even for infinite $G$. Hence $H_*(\widetilde{W},\widetilde{\partial_+ W};\Z)=0$. By Whitehead's theorem, $\partial_+ W\hookrightarrow W$ is also a homotopy equivalence, so $(W;M,\partial_+ W)$ is a smooth $h$-cobordism relative to $\partial M$, proving~\eqref{itm:handles-real} (with $U_5(G)=T_2(G)$ for $C_5,(C_5)^2,\Dih((C_5)^r),A_5$ by Theorem~\ref{thm:main}).

For~\eqref{itm:handles-class}, assume $d\ge 5$, so $\dim W' = d+1 \ge 6$. Use the relative smooth $s$-cobordism theorem of Barden, Mazur and Stallings~\cite{Ker1965}, in the boundary convention stated in~\cite[\S1, opening paragraphs]{KP2026} (compare~\cite[Theorem~1.1.5]{DGM2013}). Torsion classifies these cobordisms up to diffeomorphism fixing $M\cup(\partial M\times[0,1])$ pointwise. Thus if $\tau(W',M)=t\in U_5(G)$, the constructed model represents $W'$. Conversely, for a relative decomposition with indices at most two, the same successive handle collapses give a \emph{simple} equivalence relative to $M$ with a finite relative CW pair of dimension at most two. This preserves $\tau(W',M)$, proving its membership in $T_2(G)$.
\end{proof}

\begin{remark}[Dimension four versus dimensions $d\ge 5$]\label{rem:d4-contrast}
For $d=4$ the realization needs neither finiteness of $G$ nor stabilization. For example take $M=L(5,q)\times S^1$ with $5\nmid q$. Projection $C_5\times\Z\to C_5$ splits the inclusion of $C_5$, so the realized classes $k[u(c)]$ are pairwise distinct. For torsion-free $G$, Cohen and Rourke~\cite[Corollary~2]{CR2001} prove that an $h$-cobordism with just one handle of each of indices one and two has zero torsion. Smooth product structure does not follow in general from vanishing torsion at $d=4$~\cite{Don1987}, \cite[\S1, opening paragraphs]{KP2026}.

Kupers and Powell~\cite[Theorem~C]{KP2026} study a particular construction by tubing with handles of indices two and three. Their Theorem~A(ii) is a separate, nonconstructive existence result. For instance, for a closed connected oriented smooth $4$-manifold with group $D_{10}$ that is homeomorphic to $X\#(S^2\times S^2)$ for a closed topological $X$, it yields inertial smooth $h$-cobordisms for every torsion, since $\SK_1(\Z D_{10})=0$. See their Example~1.5 and Remark~3.7 for the distinction. Our odd-class obstruction concerns decompositions with indices at most two.
\end{remark}

Finally, we record the exact scope of the cyclic example for relative two-complexes and group presentations over a fixed base.

\begin{proposition}[Relative simple-homotopy separation over a fixed cyclic relator]\label{prop:fixed-base}
Let $B$ be the finite presentation $2$-complex of $\langle c\mid c^5=1\rangle$, and form $K(W_c):=B\cup e^1_x\cup e^2_{W_c}$ and $K(x):=B\cup e^1_x\cup e^2_x$.
\begin{enumerate}
\item\label{itm:fb-cw} Both inclusions $B\hookrightarrow K(W_c)$ and $B\hookrightarrow K(x)$ are homotopy equivalences, so $K(W_c)$ and $K(x)$ are homotopy equivalent relative to $B$, yet no finite sequence of cellular expansions and collapses (of any cell dimension) fixing $B$ carries $K(W_c)$ to $K(x)$.
\item\label{itm:fb-pres} In the free group $F(c,x)$, the relator pairs $(c^5,W_c(x))$ and $(c^5,x)$ have the same normal closure $\ncl{c^5,x}_{F(c,x)}$, yet $(c^5,W_c(x))$ cannot be carried to $(c^5,x)$ by any finite sequence of operations over the fixed base relator $c^5$ consisting of inverting a moving relator, conjugating a moving relator in $F(c,x)$, multiplying a moving relator by a conjugate of $(c^5)^{\pm 1}$ or of another distinct moving relator, and adjoining or deleting an isolated generator--relator pair $(y_j,y_j)$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:refute-cohen}(2), $B\hookrightarrow K(W_c)$ is a homotopy equivalence with $\tau(K(W_c),B)=-[u(c)]\ne 0$ in $\Wh(C_5)$, whereas $K(x)$ collapses directly to $B$ with $\tau(K(x),B)=0$. Since relative expansions and collapses fixing $B$ preserve $\tau(-,B)\in\Wh(\pi_1 B)$, \eqref{itm:fb-cw} follows.

For~\eqref{itm:fb-pres}, take the preimage of the equality of normal closures in Lemma~\ref{lem:splitting} under $F(c,x)\twoheadrightarrow C_5*\langle x\rangle$. Its kernel is normally generated by $c^5$, giving the asserted equality in $F(c,x)$. Now every intermediate tuple $(c^5;r_1,\ldots,r_m)$ in $F(c,x,y_1,\ldots,y_{m-1})$ along such a move sequence has $r_1,\ldots,r_m$ in the kernel of the projection $F(c,x,y_1,\ldots,y_{m-1})\to C_5$ sending $c\mapsto c$ and $x,y_j\mapsto 1$, and defines a projected Fox matrix $\bar{A}\in M_m(\Z C_5)$. Inverting $r_i$ multiplies row~$i$ of $\bar{A}$ by $-1$; conjugating $r_i$ by $w$ multiplies row~$i$ on the left by $\bar{w}\in C_5$; multiplying $r_i$ by $w(c^5)^{\pm 1}w^{-1}$ leaves $\bar{A}$ unchanged (since $\partial(c^5)/\partial x=\partial(c^5)/\partial y_j=0$); multiplying $r_i$ by $w r_k^{\pm 1} w^{-1}$ ($k\ne i$) adds $\pm\bar{w}$ times row~$k$ to row~$i$ (an elementary row operation over $\Z C_5$); and adjoining or deleting $(y_j,y_j)$ adds or removes an isolated identity block. Thus invertibility over $\Z C_5$ and the Whitehead class $[\bar{A}]\in\Wh(C_5)$ are invariant throughout the sequence. Initially $[\bar{A}]=[u(c)]\ne 0$ by Lemma~\ref{lem:nonzero-wh}\eqref{itm:wh-det}, whereas at $(c^5,x)$ one has $[\bar{A}]=[1]=0$, a contradiction.
\end{proof}

\section{Verification, reproducibility, and formalization boundaries}\label{sec:checks}

Table~\ref{tab:checks} distinguishes exact operations from numerical checks. The latter check signs already proved symbolically. Only the finite word identities of Appendix~\ref{app:cert} are used as a certificate. Testing a few ranks cannot prove the general classification.

\begin{table}[htbp]
\centering
\caption{Finite checks on the arguments.}\label{tab:checks}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Check & Target & Method and outcome \\
\midrule
Free kernel & Lem.~\ref{lem:splitting}, App.~\ref{app:cert} & All $59$ products, $354$ printed fields and $177$ orbit tests pass. All $59$ products contribute to row $59$. The dependency depth is $31$. The largest stored word has length $10$ and the largest raw product length $20$. All $1{,}294$ single sign changes fail with the specified endpoint. \\
Fox rows & Lemmas~\ref{lem:nonzero-wh}, \ref{lem:comp} & $u(c)u(c^2)=1$. Substitution in $W_c$ of $W_c$ and $W_{c^2}$ gives rows $u(c)^2$ and $1$. The character values at $\zeta,\zeta^2$ were checked numerically against $-\varphi^{-2},-\varphi^2$. \\
Short words & Prop.~\ref{prop:min-five}, Rem.~\ref{rem:connelly-kp} & The $10$ single letters give monomials. The $1{,}000$ triples give $270$ signed monomials, $610$ nonunits and $120$ other units. With $c$ fixed as in~\eqref{eq:connelly-perms}, there are $6$ solutions in $S_5$ for $r_{\mathrm{Con}}$ and $1$ for $W_c$. \\
Finite groups & Lem.~\ref{lem:d10-transfer}, Prop.~\ref{prop:d10-class}, Thm.~\ref{thm:main}\eqref{itm:main-dih-a5} & Integral norm and inverse identities, normalizer orders $4,6,10$ in $A_5$, and~\eqref{eq:gram-orthogonality} for $r=1,\ldots,4$. The formula in Lemma~\ref{lem:elementary} gives dimensions $0,0,10,100$. The three-dimensional rotation determinants were also checked numerically. \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Reproducing the checks from the printed text}
The following procedures use only the printed data.
\begin{enumerate}
\item Encode \texttt{a,b,c,d,e} as $+1,+2,+3,+4,+5$ and \texttt{A,B,C,D,E} as $-1,-2,-3,-4,-5$. Start from $V_0=(-1,-3,+2,+5,+3)$ (\texttt{ACbec}). For a word $w=(g_1,\ldots,g_n)$, its symmetry orbit (at most $10n$ words for $n>0$, with repetitions discarded) consists of all uniform shifts $\operatorname{sh}_k(v)$ ($0\le k\le 4$, mapping $\pm j\mapsto\pm(1+((j-1+k)\bmod 5))$) of all cyclic rotations of $w$ and of its formal inverse $(-g_n,\ldots,-g_1)$.
\item For each row $\mathtt{\backslash step}\{i\}\{j\}\{k\}\{P\}\{Q\}\{V_i\}$ ($1\le i\le 59$), verify $0\le j<i$, $0\le k<i$, $P\in\operatorname{orb}(V_j)$, $Q\in\operatorname{orb}(V_k)$, and $V_i\in\operatorname{orb}(\operatorname{cycred}(P\cdot Q))$, where $\operatorname{cycred}$ cancels adjacent opposite pairs $g,-g$ and then cancels opposite outer ends until none remain. Confirm $V_{59}=(+1)$ (\texttt{a}). For the mutation test, switch the case of a single letter in one of $P,Q,V_i$ and repeat, requiring the literal final letter \texttt{a}. For example, \texttt{A} is in the same orbit as \texttt{a} but fails the endpoint test.
\item For the neighboring five-letter control $X_0^{-1} X_2^{-1} X_1 X_3 X_2$ (replacing index~$4$ in $W_c$ by~$3$), send $c$ and $x$ into the subgroup $C_{11}\rtimes\langle9\rangle$ of order $55$ in the full affine group of order $110$ via $c(z)=9z$ and $x(z)=z+1$ ($z\in\F_{11}$); then $(c^m x c^{-m})(z)=z+9^m$, so $X_0^{-1} X_2^{-1} X_1 X_3 X_2$ acts as translation by $-1-9^2+9+9^3+9^2=-1+9+3=11\equiv 0\pmod{11}$ while $x\ne\id$, showing immediately without coset enumeration that the altered extension is proper.
\item For each short signed word form the vector of signed exponent sums and the determinant of the $5\times5$ circulant with that row. This is the regular multiplication determinant up to ordering, so absolute value one is equivalent to being a unit. Among the $610$ nonunits, $250$ have all signs equal and fail augmentation. The other $360$ reduce to the modular tests in Proposition~\ref{prop:min-five}. For the $25$ normalized pairs, the absolute determinants $1,11,31$ have multiplicities $13,8,4$. For the permutation counts substitute each $x\in S_5$, with the rightmost permutation acting first.
\item In the dihedral ring use cyclic convolution and $hg=g^{-1}h$. As a check on composition order take $P=gxg^{-1}$ and $Q=hxh^{-1}$, so $A(P\circ Q)=gh\ne hg$. For normalizers, enumerate the even permutations carrying a generator of each subgroup to a generator. For the Gram products take vectors with first nonzero coordinate $1$ on both sides of the pairing, form the matrix in~\eqref{eq:gram-orthogonality}, and take integer row dot products. For numerical checks substitute the two rotation angles of Proposition~\ref{prop:d10-class}, using a perpendicular half-turn for $h$. The signs follow exactly from the norm formula.
\end{enumerate}

\subsection*{Scope of formalization obligations}
There are no formal proof claims. A formalization would need to distinguish the following tasks.
\begin{itemize}
\item The finite check in Appendix~\ref{app:cert} needs a proof that every permitted operation preserves membership in the indicated normal closure. The algebraic counterexample additionally needs the prescribed retraction, the Fox computation and the determinant map on the stable Whitehead quotient. The support calculation for $u(c)$ can then detect nonvanishing without a classification of $\Wh(C_5)$.
\item Generation of $\Wh(C_5)$, the conductor calculation, integral induction, the degree obstruction and the geometric arguments require their own proofs or precise library theorems. A check of any finite table alone supplies none of these.
\end{itemize}

\clearpage
\appendix
\section{A 59-product free-group normal-closure certificate}\label{app:cert}

Write \texttt{a,b,c,d,e} for the free generators $X_0,X_1,X_2,X_3,X_4$ of $N=\ker(C_5*\langle x\rangle\to C_5)$, where $X_m=c^m x c^{-m}$, and write capitals \texttt{A,B,C,D,E} for their inverses $X_0^{-1},\ldots,X_4^{-1}$. Begin at row~$0$ with $V_0=\mathtt{ACbec}$, representing $W_c = X_0^{-1} X_2^{-1} X_1 X_4 X_2$. In each row $i\in\{1,\ldots,59\}$ below, the words $P$ and $Q$ belong to the symmetry orbits of $V_j$ and $V_k$ ($0\le j,k<i$) under cyclic rotation, formal word inversion, and uniform index shift modulo~$5$, in any combination; freely and cyclically reducing the concatenation $PQ$ and applying the same allowed operations produces $V_i$. In row~$1$, for example, inverting $V_0=\mathtt{ACbec}$ to $\mathtt{CEBca}$, shifting indices by $+3$ modulo~$5$ to $\mathtt{ACEad}$, and rotating the trailing $\mathtt{d}$ to the front yields $P=\mathtt{dACEa}$; shifting $V_0$ by $+4$ modulo~$5$ to $\mathtt{EBadb}$, inverting to $\mathtt{BDAbe}$, and moving the first two letters to the end yields $Q=\mathtt{AbeBD}$. Their concatenation $\mathtt{dACEaAbeBD}$ reduces freely to $\mathtt{dACEbeBD}$ and cyclically to $\mathtt{ACEbeB}$, which shifts by $+1$ modulo~$5$ to $\mathtt{BDAcaC}$ and rotates its last two letters to the front to give $V_1=\mathtt{aCBDAc}$. Every operation preserves membership in $\ncl{c^k W_c c^{-k} : 0\le k\le 4}_N=\ncl{W_c}_{C_5*\langle x\rangle}$, so row~$59$ in Table~\ref{tab:certificate} ($V_{59}=\mathtt{a}=X_0=x$) proves $x\in\ncl{W_c}_{C_5*\langle x\rangle}$.

\newcommand{\step}[6]{#1&#2&#3&#4&#5&#6\\}
\begin{table}[p]
\centering
\caption{The 59-product free-group normal-closure certificate ($V_0=\mathtt{ACbec}$, $V_{59}=\mathtt{a}$).}\label{tab:certificate}
\fontsize{7.7}{8.5}\selectfont\ttfamily
\setlength\tabcolsep{3.5pt}
\begin{tabular}{rrrlll}
\toprule
$i$&$j$&$k$&$P$&$Q$&$V_i$\\
\midrule
\csname @@input\endcsname certificate.tex
\bottomrule
\end{tabular}
\end{table}

\clearpage
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}